\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=.97in,vmargin=.94in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{valid}{HTML}{006960}
\definecolor{fail}{HTML}{AB421F}
\definecolor{ink}{HTML}{24364A}
\tikzset{paper/.style={font=\footnotesize,color=ink,>=Stealth},
good/.style={->,valid,line width=1pt},
bad/.style={->,fail,dashed,line width=.95pt},
tagbox/.style={draw=ink!42,rounded corners=2pt,fill=ink!3,inner sep=5pt,align=center},
dotpt/.style={circle,inner sep=1.8pt,fill=valid}}
\usepackage{setspace}

\usepackage{enumitem}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\fixed}{\mathcal F}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\dd}{\,d}
\usepackage[numbers,square,sort&compress]{natbib}
\newtheorem{auxlem}{Lemma}

\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Directional Maximal Operators in Higher Dimensions: A Counterexample and a Characterization},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Om}{\Omega}
\newcommand{\rk}{\mathcal R}
\newcommand{\one}{\mathbf 1}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\dist}{\operatorname{dist}}
\allowdisplaybreaks[2]
\begin{document}
\title[Directional maximal operators and adaptive trees]{Directional maximal operators in higher dimensions:\\ A counterexample and a characterization}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\begin{abstract}
We disprove the Kroc--Pramanik characterization of directional
maximal operators in every dimension $D\ge3$, even when the recursive test includes all gaps at the limit point.
For $D\ge2$ and $\Omega\subset S^{D-1}$, we prove that the line and
tube maximal operators are both bounded on $L^p(\mathbb R^D)$ for
every $1<p<\infty$ if and only if $\Omega$ admits no Kakeya-type sets.
This is equivalent to restricted weak type $(p,p)$ for at least one
of the two operators at some $1\le p<\infty$, and also to a uniform
bound on the depth of full binary trees with leaves $\omega_s\in\Omega$
for which a common linear form $h$, nonzero on all leaves, and
linear forms $\ell_v$ at the internal vertices satisfy
\[
 \left|\frac{\ell_v(\omega_s)}{h(\omega_s)}-i\right|\le\tfrac1{10}
 \quad\text{whenever }s\text{ begins with }vi,\quad i\in\{0,1\}.
\]
\end{abstract}
\maketitle
\tableofcontents
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\clearpage

\section{Introduction}
\subsection{The directional maximal problem}

In the plane, finite-order lacunarity links the boundedness of
directional maximal operators to the absence of Kakeya-type sets.
In higher dimensions a natural question is whether one can test
this condition on every planar projection, uniformly in the plane.
We construct a set that passes all these tests and still supports
Kakeya-type sets. The distinction lies in whether a projection
can change after each split.

For $\Om\subset S^{D-1}$, $D\ge2$, identify opposite directions when
taking averages. Write
\begin{equation}
 D_\Om f(x)=\sup_{\omega\in\Om,\ t>0}
 \frac1{2t}\int_{-t}^t |f(x+s\omega)|\,ds,\qquad
 M_\Om f(x)=\sup_{\substack{x\in P\\ P\parallel\Om}}
 \frac1{|P|}\int_P|f|.
\end{equation}
Here $P$ is a solid circular cylinder of length $L>0$ and radius
$0<r\le L$ with axis parallel to an allowed direction.
The symbol $AP$ multiplies the length by $A\ge1$ about the midpoint
and preserves the radius. We say that $\Om$ admits \emph{Kakeya-type
sets} if for a fixed $A$ there are families of such tubes with lengths
at least one and radii at most $\delta_n\downarrow0$ for which
\begin{equation}\label{eq:kak}
 E_n=\bigcup P,\qquad E_n^*(A)=\bigcup AP,\qquad
 0<|E_n|<\infty,\qquad |E_n^*(A)|/|E_n|\longrightarrow\infty .
\end{equation}
We use Lebesgue measure and require the unions in \eqref{eq:kak}
to be measurable. All tube families we construct are finite.

For general direction sets we test bounds uniformly on finite
subsets. Restricted weak type $(p,p)$ means
$|\{T\one_E>\alpha\}|\le (C/\alpha)^p|E|$ for $0<|E|<\infty$
and $\alpha>0$. In the bounded case the set of axes will be countable,
so the usual pointwise formulation follows. In the unbounded case
the tests use actual finite collections of directions and bounded sets.

For a single direction the estimate for $p>1$ follows by integrating
the one-dimensional Hardy--Littlewood inequality over the transverse
variables. For $N$ directions one can take the $p$th power of the
supremum, bound it by the sum of the $p$th powers and obtain
\begin{equation}
 \|D_\Om\|_{p\to p}\le N^{1/p}\|M_{\R}\|_{p\to p}.
\end{equation}
This elementary bound explains why a classification of infinite
families must detect uniformity. Every finite subset passes the
qualitative boundedness test. The question is what can force bounds
that survive the addition of arbitrarily many directions.

The geometric test in \eqref{eq:kak} also makes sense for finite
families one at a time. A single tube gains a factor $A$ under
extension. If the original tubes overlap heavily in one region,
their extended portions can occupy much more than $A$ times the
measure of the original union. Such a gain measures a property of
the arrangement of the axes and positions. It can occur even when
every axis is arbitrarily close to one limiting axis. The example
below has this property after deletion of a finite initial segment.

\subsection{Historical development}
The planar theory developed from the lacunary estimates of
\citet{NSW} and the iterated lacunary estimates of \citet{SS}.
For finite sets of arbitrary directions, \citet{Katz} studied
the dependence of the maximal estimate on the number of directions.
The Cantor construction of \citet{BK} led to the dichotomy
formulated by \citet{Bat}. As \citet{KLP} explain, a gap in the
original separation argument requires care in stating the planar
criterion. Their corrected formulation uses admissible lacunarity.
We give the precise convention used here in Section~\ref{sec:shadow}.

In two ambient dimensions a direction chart has one real coordinate.
Subdividing the coordinate interval simultaneously orders the
directions and organizes the possible directions of a line segment.
In higher dimensions passing to a plane preserves the second
feature for the projected segments but can identify many different
locations in the original chart. One can try to retain every
planar projection and ask for estimates uniform over the plane.
A central issue here is how different projections are used in a
single family of segments.

\citet[Theorems A and C]{PR} obtained a localization
inequality and a characterization involving a norm-dependent choice
of slices. They asked whether the boundedness class depends on $p$
and discussed the possibility of dissecting families whose planar
shadows are uniformly lacunary. A shadow is the normalized orthogonal
projection onto a plane, discarding zero projections.

The distinction between the two results in \citet{PR} matters here.
Theorem A gives an upper estimate once a simultaneous family of
coordinate cuts has been supplied. The class in Theorem C uses
a slice whose norm is nearly maximal among the slices. That
choice involves the operator and the exponent. The geometric
condition in this paper uses only the values of finitely many
linear forms on finitely many directions at a time.

The higher-dimensional question is also discussed in
\citet[Section 2]{Halo}. The special Cantor family in the 2016
article by \citet{Cantor} is distinguished there from a general
criterion. In the plane, the role of quantitative separation of
branches in passing from a tree to a configuration of segments
is discussed in \citet{KLP}. A different construction for planar
convex bases appears in \citet[Section 2]{Sol}. We will work with
real-valued functions on the actual directions at the leaves.
The tolerance in their values is part of the geometric definition.
This lets us track the error of the tests along a complete segment.

\subsection{Failure of the Kroc--Pramanik characterization}
\citet[Theorem 1.3]{KP} proposed an equivalence
between the following properties, in their original order.
\begin{enumerate}
\item The direction set is sublacunary in the sense of their Definition 2.7.
\item It admits Kakeya-type sets.
\item Both operators are unbounded on $L^p$ for every $1<p<\infty$.
\end{enumerate}
The first condition means that no uniform finite-order lacunary
cover exists for the scalar coordinates of all relatively compact
parts of all unit-distance sections of the positive cone. We use $D=d+1$ in comparing dimensions with \citet{KP}.

There are two separate questions about (1). The literal recursion
in \citet{KP} can leave an interval untested, as explained in
Section~\ref{sec:shadow}. A natural repair tests all gaps after
adjoining the limit point. The more substantial question is
whether the repaired hypothesis forces a bound. Our example
passes the covering tests with monotone controlling sequences,
uniformly even as a plane approaches a position at which some
of the directions project to zero.

\subsection{Main results}

\begin{main}[A counterexample]\label{th:ex}
For every $D\ge3$ there is a countable $\Om\subset S^{D-1}$ with
exactly one accumulation point and the following properties.
For every pair $L,H$ of real linear forms, every bounded part of
\begin{equation}
 \{L(\omega)/H(\omega):\omega\in\Om,\ H(\omega)\ne0\}
\end{equation}
is covered by at most an absolute number of lacunary sets of order
at most two with constant $1/2$, even with the complete gaps of
Definition~\ref{def:gaps}. Yet \eqref{eq:kak} holds with $A=12$,
$\delta_n=2^{-n}$ and ratio at least $c\log(n+1)$ for $n\ge2$.
Both operators fail restricted weak type for every $1\le p<\infty$.
\end{main}

The same set therefore satisfies (2) and (3) while failing (1).
This contradicts both reverse implications to (1) and the sufficient
condition in \citet[Theorem 2.8]{KP}. We will also prove the forward
implication from (1) to (2) under a complete-gap convention.

\medskip
Here is the geometric invariant in our replacement theorem.
Choose representatives of axes in a common affine hyperplane $h=1$.
Two groups can be separated at a vertex if a scalar affine function
takes values close to zero on one group and close to one on the
other. The choice at the next vertex may use the outcome of this test.

\begin{defn}\label{def:rank}
Let $S\subset\R^D\setminus\{0\}$ and fix $\eta=1/10$.
A tree of depth $n$ on $S$ has a leaf $\omega_s\in S$
for each $s\in\{0,1\}^n$, a real linear form $h$ nonzero on the
leaves, and a real linear form $\ell_v$ for each proper prefix $v$.
For every $i=0,1$ require
\begin{equation}\label{eq:tree}
 \left|\frac{\ell_v(\omega_s)}{h(\omega_s)}-i\right|\le\eta
 \qquad\text{whenever }vi\text{ is a prefix of }s.
\end{equation}
Let $r_h(S)$ be the supremum of the possible depths on $S$ for
fixed $h$, ignoring its zeros. Put $\rk(S)=\sup_h r_h(S)$.
Depth zero requires one eligible leaf and the empty supremum is $-1$.
We call $\rk$ the adaptive rank.
\end{defn}

The bands are disjoint, so leaves represent distinct axes. The
definition is invariant under rescaling individual representatives,
invertible linear maps and linear embeddings. Indeed forms pull back
and forms on a subspace extend. A constant on the chart can be added
to a numerator by adding a multiple of $h$.

\begin{main}[Characterization]\label{th:char}
In every finite dimension the following are equivalent.
\begin{enumerate}
\item $\rk(\Om)<\infty$.
\item At least one of $D_\Om,M_\Om$ is of restricted weak type
$(p,p)$ for some $1\le p<\infty$.
\item Both are bounded on $L^p$ for every $1<p<\infty$.
\item $\Om$ admits no Kakeya-type sets.
\end{enumerate}
In (3) the constants depend only on $D,p$ and an upper bound for
$\rk(\Om)$. Any fixed $0<\eta<1/2$ gives the same finite-rank class.
\end{main}

This answers the question of \citet{PR} about dependence on the
exponent. A single restricted weak estimate for either operator,
even at $p=1$, implies strong estimates for both at every
$1<q<\infty$.

For reference we state the two estimates that will prove the
characterization. Write $\rk_\eta$ when the tolerance needs to be
specified.

\begin{main}[Geometric realization]\label{th:real}
Let $0<\eta<1/2$ and $n\ge2$. Put
\begin{equation}
 B_n=\max\{1,\ceil{800n\eta/(1-2\eta)}\},\qquad
 H_0=0,\quad H_{j+1}=B_n(H_j+1).
\end{equation}
If $\rk_\eta(S)\ge H_n$, then for each $\delta>0$ one can use
at most $2^n$ axes of $S$ to obtain a finite family of circular
tubes of lengths at least one and radii at most $\delta$ with
\begin{equation}
 \frac{|\bigcup 12P|}{|\bigcup P|}\ge c\log(n+1).
\end{equation}
A tree of depth $n$ already at tolerance $1/(400n)$ suffices.
The constant $c>0$ is independent of the chart and dimension.
\end{main}

\begin{main}[Analytic estimate]\label{th:analytic}
For $0<\eta<1/2$, $\rk_\eta(S)\le R<\infty$ and $1<p<\infty$,
\begin{equation}
 \|D_S f\|_p+\|M_S f\|_p\le C(D,p,\eta,R)\|f\|_p.
\end{equation}
The same constant applies to every finite subfamily and to the full
family, which then has at most countably many axes.
\end{main}

The two estimates have different forms of uniformity. In
Theorem~\ref{th:real} the size of the region on which the tubes
are built can depend on all the linear forms. The gain and the
extension factor are independent of this region. In
Theorem~\ref{th:analytic} the coordinates used for each individual
cut can have arbitrary condition number. The norm bound depends
only on the listed parameters.

Figure~\ref{fig:logic} compares the two criteria on the unbounded
side of the characterization. For the set in Theorem~\ref{th:ex},
every fixed projection passes the covering test, yet the $n$th
block supports an adaptive tree of depth $n$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\foreach \x/\titletext in {0/Fixed projections,7.65/Adaptive tests}{
\begin{scope}[xshift=\x cm]
\node[font=\small\bfseries] at (0,3.65) {\titletext};
\node[tagbox] (k) at (-1.93,0) {Kakeya-type\\sets};
\node[tagbox] (u) at (1.93,0) {Both operators\\unbounded};
\draw[good,<->] (k)--(u);
\ifdim\x cm=0pt
\node[tagbox] (s) at (0,2.65) {Sublacunarity};
\draw[good] (s.south west) -- (k.north west);
\draw[bad] (k.north east) -- ([xshift=-2mm]s.south);
\draw[bad] (u.north) -- (s.south east);
\foreach \a/\b in {k.north east/s.south,u.north/s.south east}{
\node[fill=white,text=fail,inner sep=0pt,font=\large] at ($(\a)!.5!(\b)$) {$\times$};}
\else
\node[tagbox,draw=valid,fill=valid!5] (s) at (0,2.65) {$\rk(\Om)=\infty$};
\draw[good] (s.south west)--node[left=2pt]{Thm.~\ref{th:real}} (k.north);
\draw[good] (u.north)--node[right=2pt]{Thm.~\ref{th:analytic}} (s.south east);
\fi
\end{scope}}
\draw[ink!20] (3.82,-.45)--(3.82,3.88);
\node[font=\footnotesize\itshape] at (3.82,-.98) {The same example (Theorem~\ref{th:ex})};
\node[text=fail] at (0,-1.53) {Uniform covers of order $\le 2$};
\node[text=valid] at (7.65,-1.53) {Trees of arbitrarily large depth};
\draw[ink!25] (-3.5,-1.95)--(11.2,-1.95);
\foreach \x/\heading in {0/Obstructions,7.65/Proof of the characterization}
\node[font=\footnotesize\bfseries] at (\x,-2.35) {\heading};
\node[align=left,anchor=north west,text=fail] at (-3.55,-2.65)
{Missing gap $(-1,0)$ \quad(\S\ref{app:gaps})\\
Projection increases splitting \quad(\S\ref{app:four})\\
Bounded trees, unbounded scalar rank \quad(\S\ref{app:all})\\
Ratio thresholds tend to $1$ \quad(\S\ref{app:loc})};
\node[align=left,anchor=north west,text=valid] at (4.15,-2.65)
{Finite rank $\to$ Borsuk--Ulam selection\\
$\phantom{Finite rank{}}\to$ dyadic cuts $\to$ bounds\\
Infinite rank $\to$ independent phases\\
$\phantom{Infinite rank{}}\to$ tube families $\to$ unboundedness};
\end{tikzpicture}
\caption{Implications for $D\ge3$. On the left, sublacunarity uses
the complete-gap convention. Crossed arrows fail by
Corollary~\ref{cor:kp}. On the right, Theorem~\ref{th:analytic}
gives the upward arrow by contraposition. Unboundedness in both
panels is on every $L^p$, $1<p<\infty$.}
\label{fig:logic}
\end{figure}

\subsection{The adaptive tree principle}
On the chart $h=1$ every leaf direction has the same speed in the
first coordinate. The other components of its velocity can be tested
by many different linear phases at once. A phase at a vertex only
has to distinguish leaves below that vertex. In the example the
appropriate phase subtracts a different affine function for each
prefix. A single projection can cancel the leading terms on very
few scales. Section~\ref{sec:example} makes this distinction quantitative.

The upper bound uses the same freedom in a different way. Two
subsets retaining full depth for a fixed $h$ cannot be separated by
any new numerator, since this would add a root. We exploit this
obstruction simultaneously for several denominators. An odd map
on the dual sphere selects one additional linear form. Its ratio
with each old form has lower-complexity pieces on every dyadic annulus.
This gives the common coordinate system needed by localization.
The choice is repeated only after a dimension, a rank, or the
number of missing coordinates decreases.

Consider one vertex with two descendant sets $T_0,T_1$. What
is required of a test at this vertex is the pair of inequalities
\begin{equation}
 \sup_{T_0}|\ell/h|\le\eta,\qquad
 \sup_{T_1}|\ell/h-1|\le\eta .
\end{equation}
It has no duties on branches which have already separated from the
vertex. In particular its coefficients may be very large there.
Each leaf, on the other hand, has to pass every test on its own
path. These two features account for the usefulness of trees both
in the example and in the proof of the upper bound.

One way to appreciate the distinction is to fix $h$ and restrict
all the numerators to the plane of forms spanned by $h$ and one
other form $L$. In the chart this permits every affine test of
one number $L/h$. The root test can use one scale and its children
can use much smaller scales. Section~\ref{sec:miss} shows that
this entire freedom still leaves the example with a uniform bound
on depth. Already on a two-dimensional affine chart the test
$Z-C_v-D_vY$ can change its normal as $v$ varies. Recovering a bit
of the construction requires that change.

\subsection{Outline of the proof}
The proof of the counterexample begins in Section~\ref{sec:shadow}
with the translation between a projective quotient and a positive
cone section. Section~\ref{sec:example} constructs the directions
and bounds every fixed quotient. Its only deferred input is the
precise-tree case of Theorem~\ref{th:real}. This input uses neither
the example nor the classification.

Sections~\ref{sec:miss} and \ref{sec:trees} treat the scalar
restriction and the general tree, respectively. We distinguish
the finite unions allowed in a covering from the choices made
at nodes of a tree. The union inequality is what permits a tree
to be refined to the precision of a moving line.

Section~\ref{sec:odd} gives the simultaneous selection argument
and the recursive geometric decomposition. Section~\ref{sec:path}
constructs tubes using linear phases. The calculation there is
probabilistic on a product of circles. Its transfer to Euclidean
space uses a large finite transverse box and does not randomize
the directions. Section~\ref{sec:upper} proves the analytic bound,
including the required dyadic case of the localization argument
of Parcet and Rogers.

Section~\ref{sec:complete} combines the estimates and proves
strict separation of the two ranks. Section~\ref{sec:applications}
discusses applications, stability and quantitative questions.
Appendix~\ref{sec:appendix} tests the specific steps in \citet{KP},
including an independent proof of a valid intermediate conclusion.
Appendix~\ref{sec:lift} gives the alternative transfer from an
actual finite planar configuration and explains its scope.

\section{Direction sets, shadows and lacunarity}\label{sec:shadow}

\subsection{Representatives, axes and positive rays}
A nonzero vector $v$ determines the positive ray $\R_+v$ and the
axis $\R v$. The line functional for $cv$ is the one for $v$ after
the substitution $s'=cs$ and replacement of $t$ by $|c|t$.
In particular reversal preserves both maximal operators. For
the section condition we keep the given rays, since a reversal
can change the part of a cone that meets one specified section.
Write
\begin{equation}
 C_\Om=\{t\omega:t>0,\ \omega\in\Om\},\quad
 V_\nu=\{X:\nu\cdot X=1\},\quad |\nu|=1.
\end{equation}
Every affine hyperplane at distance one from zero has this form,
with the sign of $\nu$ chosen by the equation. The nearest point
to zero is $\nu$ itself. Every other choice of origin in $V_\nu$
differs by a vector in $\nu^\perp$. A coordinate system consists
of such an origin and an orthonormal basis of $\nu^\perp$.

\subsection{What must be uniform}
For each bounded scalar set one may choose special sequences at
all stages of its recursive cover. The section condition asks for
three parameters chosen before seeing the section. In order,
these are a finite depth $q$, a number $0<\lambda<1$, and a
finite cover size $R_0$. They must work for each of the choices
\begin{equation}
 \nu,\quad U\subset C_\Om\cap V_\nu\text{ relatively compact},
 \quad X_0\in V_\nu,\quad e\in S^{D-1}\cap\nu^\perp.
\end{equation}
The set tested is $\{e\cdot(X-X_0):X\in U\}$. Every such $e$
can be completed to an orthonormal basis. A finite set $U$ is
always allowed, with no uniform bound imposed on its diameter.
This last observation will be useful for directions nearly
parallel to the hyperplane through zero with normal $\nu$.

\subsection{Two conventions}
Definitions 2.1--2.2 of \citet{KP} allow geometric decay of the
distance to a limit and test intervals $[a,b)$ with $a,b$ successive
in the ordered set of sequence values. The sequence
$-1,1/2,1/4,\ldots$ has no successor to $-1$. Thus every subset
of $(-1,0)$ passes the order-one test. Moving the sequence by a
positive affine map gives this conclusion for every bounded set.
We state explicitly the stronger convention used here.

\begin{defn}[Complete gaps]\label{def:gaps}
Order zero means at most one point. For order at most $q\ge1$
take a sequence converging to $a$ with
$|a_{j+1}-a|\le\lambda|a_j-a|$, $0<\lambda<1$.
Include $a$ among the division points. A bounded set must lie
strictly between the extreme division points and its intersection
with each complementary interval there must have order at most
$q-1$. Division points may be retained. A uniform cover uses a
bounded number of such sets with common $q,\lambda$.
\end{defn}

Our positive covering statements will use one-sided monotone
sequences avoiding the tested set. They also give the half-open
interval convention in \citet{KP}.

At each recursion the set of division points, including its limit,
is closed. Every point between the extremes belongs either to
that closed set or to exactly one open gap. This makes the choice
at the limit unambiguous. The ability to keep division points
does not add arbitrary subsets of a gap. In particular the set
of division points is countable, and induction shows that every
finite-order set is countable. A singleton has every positive
order by taking a monotone sequence with that singleton in a
single gap. More generally the classes are nested by induction,
and intersections with arbitrary subsets preserve a cover.

\subsection{Section coordinates and normalized projections}
\begin{lem}[Coordinates of a shadow]\label{lem:chart}
For a unit normal $\nu$ and a unit $e\perp\nu$, a coordinate on
$\nu\cdot X=1$ of a point of the positive cone has the form
\begin{equation}
 \frac{e\cdot\omega}{\nu\cdot\omega}-e\cdot X_0,\qquad
 \nu\cdot\omega>0.
\end{equation}
Thus the covering assertion of Theorem~\ref{th:ex} suffices for
Definition 2.7(i) of \citet{KP}, uniformly in all choices.
\end{lem}
\begin{proof}
Solve for the positive scalar multiplying $\omega$ and take the
inner product with $e$ after subtraction of the base point $X_0$.
Relative compactness gives a bounded range. To describe the whole
plane shadow choose the larger absolute component as denominator
and separate its two signs. Zero projections disappear and a zero
denominator is handled by the other chart. Normalizing a projected
vector leaves its slope unchanged. On $[-1,1]$ conversion to angle by
$\arctan$ is bi-Lipschitz with constants $1/2,1$ in the derivative.
The annular formulation below also controls these angle coordinates.
\end{proof}

To check the choice of basis explicitly let $H=\nu\cdot\omega$,
$L=e\cdot\omega$. In another orthonormal frame of the same plane
the slope is
\begin{equation}
 u'=\frac{\alpha u+\beta}{\gamma u+\delta},
 \quad u=L/H,\quad
 \alpha\delta-\beta\gamma\ne0.
\end{equation}
If $\gamma u+\delta=0$, the new second component is nonzero
for a nonzero projection, and the reciprocal chart assigns it
coordinate zero. Vectors with $H=0$ and $L\ne0$ account for a
single projective value. If $H=L=0$ both projections vanish, so
there is no projected axis. Restricting to a sign of either
component is just a restriction to a subset.

There is also a useful description for arbitrary independent
linear forms. Identifying them with vectors, write
$H=|H|\nu$ and $L=\alpha\nu+\beta e$ with $\beta>0$.
Then
\begin{equation}
 \frac{L(\omega)}{H(\omega)}
 =\frac{\alpha}{|H|}+
 \frac{\beta}{|H|}\frac{e\cdot\omega}{\nu\cdot\omega}.
\end{equation}
In particular a finite selection of quotient values can be
realized using at most two sections. Choose one representative
per value and separate the signs of $H$. Each of the resulting
finite subsets of $V_\nu$ or $V_{-\nu}$ is relatively compact.
For infinite bounded sets of values the points realizing them
need not stay bounded in the other coordinates. We shall use
finite selections when passing in this direction.

\subsection{An annular formulation}
We say that a family of real sets has uniform annular order zero
if cardinalities are uniformly bounded. For order at most $q$ allow
a uniformly bounded union of parts, each with a center $a$ such that
the intersections with
\begin{equation}
 2^j\le |u-a|<2^{j+1},\qquad j\in\Z,
\end{equation}
form a family of uniform order at most $q-1$. The center itself
may be added. All bounds at lower levels are uniform over the
previous choices. This language also applies to unbounded sets.

\begin{lem}\label{lem:ann}
Uniform annular order $q$ gives uniform complete-gap covers of order
at most $q$ with constant $1/2$ on bounded parts. Conversely uniform
complete-gap covers give uniform annular order at most $q$.
Subsets, bounded finite unions and arbitrary real fractional linear
changes of coordinate preserve uniform annular order, with the pole
deleted. The bounds for the last operation are independent of the map.
\end{lem}
\begin{proof}
At order zero split into singletons. At every positive order handle
the center separately and use separate sequences $a\pm b2^{-j}$,
$j\ge0$, for the two sides. Choose $b$ larger than the range of
distances. Finite annular order implies countability by induction,
so $b$ can avoid all coincidences. Each gap meets at most two old
annuli. Cover it by the inductive assertion and restrict each
covering set to the gap. Number the pieces within each gap and
take unions across gaps with the same number. This proves the
first assertion including the strict endpoint requirement.

Conversely a distance annulus contains at most
$2+\lceil\log 2/\log(1/\lambda)\rceil$ noncentral division points,
by geometric decay. Its two components meet at most that number
plus two gaps. Apply induction to those gaps and add the division
points as singletons. Subsets and unions follow from the definition.

An affine change carries one annulus back into at most two
consecutive annuli. More generally a bi-Lipschitz map of the line
with bounded distortion works by induction, since the number of
annuli met is bounded in terms of the distortion. For the angle
map above extend linearly outside the chart with slope $1/2$.
It remains to check $u\mapsto1/(u-p)$. For a part centered at
$a=p$ the order of radii is reversed. Otherwise put $b=|a-p|$.
On $|u-a|\le b/2$ the image distance to $1/(a-p)$ is comparable
to $|u-a|/b^2$. On $|u-a|\ge2b$ the image distance to zero is
comparable to $1/|u-a|$. In either part each image annulus meets
images of boundedly many old annuli, where induction applies.
The intermediate region itself lies in boundedly many old annuli.
This proves the claim since every nonconstant fractional linear map
is affine or a composition of two affine maps and one inversion.
\end{proof}

\subsection{Keeping track of the cover size}
Here is an explicit way to read the uniformities in
Lemma~\ref{lem:ann}. Suppose the numbers of parts permitted at
successive orders are $K_q,\ldots,K_1$ and the last cardinality
bound is $K_0$. All can be taken positive integers. The recursion
\begin{equation}
 P_0=K_0,\qquad P_j=K_j(1+4P_{j-1})
\end{equation}
bounds the number of monotone-sequence sets on any bounded part.
Indeed the center costs a singleton and each side requires at
most $2P_{j-1}$ labels, since a gap has ratio two in distance.
No summation over the infinitely many gaps occurs. For a fixed
label take the union of the pieces bearing it. Its intersection
with a given gap is exactly that gap's piece or the empty set.
The top controlling sequence for the label is the common sequence
on the side under consideration.

For later comparisons suppose instead that distances in a group
are between $c_0 r$ and $C_0 r$, where $0<c_0\le C_0$.
If the parameters $r$ range over a list with adjacent ratios
at least $G>1$ in increasing order, an annulus $[b,2b)$ sees
only parameters in $[b/C_0,2b/c_0]$. The number of groups seen
is therefore at most
\begin{equation}\label{eq:count}
 1+\floor{\log(2C_0/c_0)/\log G}.
\end{equation}
The same reasoning applies to separated intervals of possible
parameters, using their nearest endpoints. This elementary bound
will control all the unions over scales in the next section.

\par\smallskip\noindent\textit{Two examples of the quantifiers.}
An unbounded geometric progression has bounded parts of uniform
order one. Although its outermost control point moves when a
larger bounded part is requested, each annulus contains boundedly
many points. In contrast an arithmetic progression of length
$N$ has finite covers depending on $N$ simply by using singletons.
Uniformity fails as $N$ grows, even after rescaling into a small
interval. To see this directly, put the grid at $0,\dots,N-1$.
For a center within distance $N$ of the grid interval, the radii
at least one are at most $2N$ and lie in $O(1+\log N)$ annuli.
The central interval of radius one meets at most three grid points.
For a center farther away all radii differ by a factor at most two.
Induction on annular order therefore bounds the number of covered
grid points by
\begin{equation}
 C(K_0,\ldots,K_q)(1+\log N)^q .
\end{equation}
The estimate also applies when the containing sets have points
off the grid, by heredity. This gives a direct check on the long
arithmetic blocks used in Appendix~\ref{sec:appendix}.

\section{Failure of the Kroc--Pramanik characterization}\label{sec:example}

We give each leaf a distinct small coordinate $t_s$. The last
coordinate records the successive choices as perturbations of affine
functions of $t_s$. At a vertex the entire affine contribution of
its ancestors can be subtracted. A fixed quotient must use the
same subtraction on every branch.

\subsection{Design of the construction}
First imagine coding the words by
$z_s=\sum s_k\delta_k$, with $\delta_{k+1}\ll\delta_k$.
The quotient $Z/X$ alone would see an arbitrarily deep binary
tree. Adding a common affine term $A+Bt_s$ would still leave
the quotient $(Z-BY)/X$ available. We need the effective slope
to change when a bit is read. At the same time the change must
be negligible at the moment of reading that bit, since the two
outcomes must lie in very thin bands.

We arrange this by attaching the term $\delta_k\rho_k t_s$ to
the digit $s_k\delta_k$. In units of $\delta_k$ the change is at
most $\rho_k t_s$. In units of all subsequent scales it is large,
even when $t_s$ is the smallest coordinate in the block. More
precisely the choice below ensures
\begin{equation}
 \delta_{k+1}\le G^{-2}\delta_k\rho_k t_s
 \qquad\text{for every leaf in the block}.
\end{equation}
The variation with $k$ of $\rho_k$ prevents a denominator from
canceling these changes at many levels. We make an analogous
choice at the block level. It will be important to account for
the order of the union of all blocks, since an order bound on
each finite configuration alone says little about that union.

\subsection{Scales and directions}
Let $G=10^6$. Enumerate binary words of lengths $n=2,3,\dots$
by consecutive positive integers $j(s)$ in order of length, using
any order within a block. Put
\begin{equation}
 t_s=G^{-j(s)},\quad \tau_n=\min_{|s|=n}t_s,\quad
 \sigma_n=G^{-n},\quad \rho_k=G^{-k}.
\end{equation}
The block amplitudes are defined by
\begin{equation}
 A_2=G^{-1},\qquad A_{n+1}=A_n\tau_{n+1}/G^2.
\end{equation}
In the block of length $n$ suppress the dependence on $n$ in
\begin{equation}
 \delta_1=A_n\sigma_n\tau_n/G^2,\qquad
 \delta_{k+1}=\delta_k\rho_k\tau_n/G^2.
\end{equation}
We use the normalized directions of the vectors
\begin{equation}\label{eq:leaf}
 (1,t_s,z_s),\qquad
 z_s=A_n(1+\sigma_n t_s)+\sum_{k=1}^n
 s_k\delta_k(1+\rho_k t_s).
\end{equation}
Let $\Om$ consist of the corresponding unit vectors.
When $D>3$ append zero coordinates before normalization. The
ratio $Y/X$ recovers $t_s$ exactly, hence different indices
give different axes.

\begin{prop}[Scale estimates]\label{prop:scale}
Within a block the tail after level $k<n$ is bounded by
$3\delta_{k+1}$, including $k=0$ for the tail after the block
term. One has
\begin{equation}
 A_n\le z_s\le2A_n,\qquad
 \delta_{k+1}/\tau_n\le G^{-2}\delta_k,\qquad
 A_{n+1}/\tau_{n+1}=G^{-2}A_n.
\end{equation}
The only accumulation point of $\Om$ is the first coordinate
vector.
\end{prop}
\begin{proof}
Each successive scale ratio is at most $G^{-2}$, and
$1+\rho_k t_s\le2$. Thus
\begin{equation}
 \sum_{l>k}\delta_l(1+\rho_l t_s)
 \le 2\delta_{k+1}\sum_{j\ge0}G^{-2j}
 <3\delta_{k+1}.
\end{equation}
Nonnegativity gives $z_s/A_n\le1+\sigma_nt_s+3\sigma_n\tau_n/G^2<2$,
and the remaining separation inequalities follow from the scale
choices. Since each block contains only finitely many leaves,
both $n$ and $j(s)$ tend to infinity along any sequence of distinct
leaves. Together with $A_{n+1}\le A_n/G^2$, this forces
$(t_s,z_s)\to(0,0)$, so the normalized vectors accumulate only at $e_1$.

\end{proof}

\subsection{Reading consecutive digits}

For a prefix $v$ of length $k-1$ write $C_v+D_v t$ for the initial
affine expression in \eqref{eq:leaf} through that prefix, including
the block term. On coordinates $(X,Y,Z)$ choose
\begin{equation}
 h=X,\qquad \ell_v=(Z-C_v X-D_v Y)/\delta_k.
\end{equation}
Explicitly, for a prefix $v=(v_1,\ldots,v_{k-1})$ these
coefficients are
\begin{equation}
 C_v=A_n+\sum_{l<k}v_l\delta_l,\qquad
 D_v=A_n\sigma_n+\sum_{l<k}v_l\delta_l\rho_l.
\end{equation}
Thus the normalized speed on a descendant with $s_k=i$ is
\begin{equation}
 \frac{\ell_v(\omega_s)}{h(\omega_s)}
 =i(1+\rho_k t_s)+\frac1{\delta_k}
   \sum_{l>k}s_l\delta_l(1+\rho_l t_s).
\end{equation}
On a leaf beginning with $vi$ the error from $i$ is at most
$\rho_k t_s+3\delta_{k+1}/\delta_k$, with the last tail zero.
Indeed the terms after $k$ form a geometrically dominated sum.
Since $j(s)\ge n-1$ and $\tau_n\le G^{1-n}$, the error is bounded by
\begin{equation}
 (1+3/G^2)G^{-n}<1/(400n).
\end{equation}
For the last comparison, $nG^{-n}$ decreases for $n\ge2$ and
$800(1+3/G^2)<G^2$. This bound holds simultaneously on every
ancestor of every leaf. The precise-tree part of
Theorem~\ref{th:real}, proved in Section~\ref{sec:path}, applies directly in each
block with its original depth. In particular the lower bound
uses just $2^n$ directions.

To see why a single quotient does not describe this construction,
put $R_v=Z-C_vX-D_vY$. Figure~\ref{fig:digits} shows the first
two decisions on the chart $X=1$. After a first digit of $1$,
subtracting only the constant $\delta_1$ would leave the term
$\delta_1\rho_1Y$ to be divided by the much smaller $\delta_2$.
The change of slope removes this term exactly.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\node[tagbox] (root) at (0,3.35) {$R_{\varnothing}/\delta_1$};
\node[tagbox] (l) at (-3.55,1.68) {$R_0/\delta_2=R_{\varnothing}/\delta_2$};
\node[tagbox,draw=valid,fill=valid!4] (r) at (3.55,1.68)
{$R_1/\delta_2=(R_{\varnothing}-\textcolor{valid}{\delta_1(1+\rho_1Y)})/\delta_2$};
\foreach \v/\i in {l/0,r/1}{
\draw[good] (root.south)--node[above=2pt] {$\i$} (\v.north);
}
\foreach \v/\x/\w/\i in {l/-5/00/0,l/-2.1/01/1,r/2.1/10/0,r/5/11/1}{
\node (leaf) at (\x,0) {$\omega_{\w}$};
\draw[good] (\v.south)--node[above=1pt,fill=white,inner sep=1pt] {$\i$} (leaf.north);}
\end{tikzpicture}
\caption{Reading the digits in the block $n=2$.
An edge marked $i$ means that the parent test differs from $i$
by less than $1/(400n)$. Both children retain the denominator $X$,
but the numerator depends on the first digit.}
\label{fig:digits}
\end{figure}

\subsection{Reduction of a fixed quotient}
We prove uniform annular order at most two. If both forms omit $Z$,
this follows from the geometric separation of the $t_s$ and
Lemma~\ref{lem:ann}. Forms dependent on the three-dimensional
span give at most one value wherever defined. Otherwise perform
invertible row operations on the two forms to eliminate $Z$ from
the denominator and give it coefficient one in the numerator.
Thus we need only consider
\begin{equation}\label{eq:fixed}
 u_s=\frac{a+bt_s+z_s}{c+dt_s},\qquad (c,d)\ne(0,0).
\end{equation}
Undoing the row operations is a fractional linear change. A missing
point at infinity contributes at most one additional finite value.

To see explicitly the effect of the change, let the original
rows have last coefficients $\lambda_1,\lambda_2$.
If $\lambda_1\ne0$, replace them by
$L_1/\lambda_1$ and $L_2-(\lambda_2/\lambda_1)L_1$.
Otherwise swap the rows first. Independence guarantees the
second new row is nonzero. The ratio can be recovered from the
new one wherever finite, by applying the inverse matrix on the
projective line. On a leaf where the new denominator vanishes
and the old one does not, the new pair represents the unique
point at infinity. Points where both original rows vanish
never enter the test. There is no lower bound on the determinant
of a change of chart in this argument.

The two regions
\begin{equation}
 \mathrm{I}:\ |c|\ge2|d|t_s,\qquad
 \mathrm{II}:\ |d|t_s\ge2|c|
\end{equation}
omit at most one leaf in the whole enumeration, because the $t_s$
are separated by factors at least $G$.

If $cd=0$ a single region suffices. Otherwise the omitted points
would satisfy $|c|/(2|d|)<t_s<2|c|/|d|$. The ratio of the
endpoints is four. This accounts at once for a possible zero
of $c+dt_s$ and for near cancellation.

\subsection{When one affine approximation controls a whole group}
For the quotient with $z_s$ replaced by $C+Dt_s$ the derivative
in $t$ is $W/(c+dt)^2$, with $W$ as below. The size of this
determinant measures whether the leading affine expression is
still visible in the quotient. In the two regions we compare
with the endpoint values at zero and at infinity respectively.

\begin{auxlem}[First-order estimate]\label{lem:first}
Suppose on a group of leaves $z_s=C+Dt_s+e_s$. If
$W=c(b+D)-d(a+C)\ne0$ and
\begin{equation}\label{eq:tail}
 |e_s|\max(|c|,|d|t_s)\le |W|t_s/4,
\end{equation}
the values in the group have uniform annular order at most one.
\end{auxlem}
\begin{proof}
Subtract $(a+C)/c$ in I and $(b+D)/d$ in II. The two remainders are
\begin{equation}
 \frac{W t_s/c+e_s}{c+dt_s},\qquad
 \frac{-W/d+e_s}{c+dt_s}.
\end{equation}
In I, \eqref{eq:tail} bounds the error in the first numerator
by $|W|t_s/(4|c|)$ and
$|c|/2\le|c+dt_s|\le3|c|/2$. Hence
\begin{equation}
 \frac12\frac{|W|t_s}{|c|^2}
 \le\left|u_s-\frac{a+C}{c}\right|
 \le\frac52\frac{|W|t_s}{|c|^2}.
\end{equation}
In II the error is at most $|W|/(4|d|)$ and the denominator
is between $|d|t_s/2$ and $3|d|t_s/2$ in modulus. Thus
\begin{equation}
 \frac12\frac{|W|}{|d|^2t_s}
 \le\left|u_s-\frac{b+D}{d}\right|
 \le\frac52\frac{|W|}{|d|^2t_s}.
\end{equation}
In particular their absolute values lie between $1/2$ and $3$ times
$|W|t_s/|c|^2$ and $|W|/(|d|^2t_s)$ respectively. Each distance
annulus therefore contains at most one value in each region.
\end{proof}

\subsection{Combining many first-order groups}
The centers supplied by the preceding argument may differ among
groups. To keep a uniform order we must find a second description,
with centers independent of the group. The next lemma uses the
scale intervals occupied by the errors. It will be applied first
to siblings of a comparison path and then to different blocks.

\begin{auxlem}[Combining groups]\label{lem:combine}
Suppose groups indexed in increasing order by $j$ already have
uniform annular order at most one for \eqref{eq:fixed}.
Let $t_s\in[\theta_j,1]$ in group $j$ and suppose for a single
affine expression $C+Dt$ that
\begin{equation}
 \Delta_j/2\le |z_s-C-Dt_s|\le2\Delta_j,\qquad
 \Delta_{j+1}/\theta_{j+1}\le\Delta_j/G^2 ,
\end{equation}
where $\Delta_j>0$ and $0<\theta_j\le1$. Then their union has
uniform annular order at most two.
\end{auxlem}
\begin{proof}
Put $W=c(b+D)-d(a+C)$ and $e_s=z_s-C-Dt_s$.
Use the two centers of Lemma~\ref{lem:first}. In region I put
$B=|W/c|$. Where $Bt_s>8\Delta_j$, the distance to the center
is comparable to $Bt_s/|c|$, giving one order across all groups.
Where $Bt_s<\Delta_j/8$, the distance is comparable to
$\Delta_j/|c|$. Each annulus meets boundedly many groups, so the
order is at most two. The remaining leaves require
$B\in[\Delta_j/8,8\Delta_j/\theta_j]$. These intervals are
pairwise disjoint, leaving at most one group.

In II put $B'=|W/d|$. For $B'>8\Delta_j$ the distance is comparable
to $B'/(|d|t_s)$, again giving order one. For $B'<\Delta_j/8$ it
is comparable to $\Delta_j/(|d|t_s)$. The intervals
$[\Delta_j,\Delta_j/\theta_j]$ are separated by factors at least
$G^2$, so each annulus again meets boundedly many groups. The
remaining range $\Delta_j/8\le B'\le8\Delta_j$ selects at most
one group. All comparisons follow by subtracting quantities with
the larger at least four times the smaller, and using the regional
denominator bounds. The argument includes $W=0$.
For precision, in the small-leading-term cases the numerator in
absolute value is between $(1/2-1/8)\Delta_j$ and
$(2+1/8)\Delta_j$. After division the constants can be taken as
$1/4$ and $17/4$ multiplying the respective scale. Thus even an
enlargement of a distance annulus by the comparison constants
cannot span the gap $G^2$ between successive parameter intervals.
In the large-leading-term cases the ratio of the error to the
main term is at most $1/4$, giving the first-order bounds above.
Finally
\begin{equation}
 8\Delta_{j+1}/\theta_{j+1}\le 8\Delta_j/G^2<\Delta_j/8 .
\end{equation}
This verifies disjointness also at the endpoints. The intermediate
group is included as a separate part in the union, since near
cancellation gives no useful estimate for the new distance there.
\end{proof}

\subsection{Inside a block}
Set $W_v=c(b+D_v)-d(a+C_v)$. At level $k$ the two children have
$W$-values differing by $\delta_k(c\rho_k-d)$. At most one level
satisfies
\begin{equation}
 |c|\rho_k/10<|d|<10|c|\rho_k .
\end{equation}
Indeed both $c,d$ must be nonzero at an exceptional level, and
two exceptional values of $\rho_k$ would differ by a factor
less than $100$. At every other level the larger of
$|c|\rho_k,|d|$ dominates the smaller by at least ten. Consequently
\begin{equation}
 \max_i|W_{vi}|\ \ge\ \tfrac12|W_{v1}-W_{v0}|
 \ \ge\ \tfrac9{20}\delta_k\max(|c|\rho_k,|d|).
\end{equation}
In particular at least one child satisfies
\begin{equation}\label{eq:child}
 |W_{vi}|\ge (2/5)\delta_k\max(|c|\rho_k,|d|).
\end{equation}
Take its entire descendant set as one group and continue along the
other child. At the possible exceptional level continue along both.
For a group removed at level $k$, the error after its child prefix
is at most $3\delta_k\rho_k\tau_n/G^2$. Since $t_s\ge\tau_n$,
\begin{equation}
 \rho_k\tau_n\max(|c|,|d|t_s)
 \le t_s\max(|c|\rho_k,|d|).
\end{equation}
Consequently the ratio of the left side of \eqref{eq:tail} to
$|W_{vi}|t_s$ is at most $7.5/G^2$. Each removed group has order
at most one.

\par\smallskip\noindent\textit{Accounting for every leaf.}
Initially only the root is active. At each ordinary step every
active vertex contributes one removed group and leaves one
active vertex. At the exceptional step there is no removed group
and the number of active vertices doubles. Each removal takes
an entire subtree, so the groups are disjoint. At termination
the unremoved leaves are exactly the active paths of length $n$.
If the exceptional level is $n$ the two final leaves themselves
are the two children of the last active vertex.

At most two paths remain. Assign groups removed before a fork to
one of the final paths and subsequent groups to the path in their
own branch. For a fixed final path $s_*$, a group removed at level
$k$ first differs from $s_*$ at bit $k$. Evaluating the full
expression of $s_*$ at the variable $t_s$ gives
\begin{equation}
 \delta_k/2\le |z_s-C_{s_*}-D_{s_*}t_s|\le2\delta_k .
\end{equation}
The first difference is $\pm\delta_k(1+\rho_k t_s)$ and the
remaining difference has modulus at most $3\delta_{k+1}$.
The use of $t_s$ on both sides of the comparison is crucial.
Replacing $t_s$ in the comparison expression by $t_{s_*}$ would
introduce $D_{s_*}(t_s-t_{s_*})$, which need not be small on
the scale $\delta_k$. Instead the two expressions are evaluated
at the same argument, and all terms before the first difference
cancel exactly. Since the two residual digits differ by at most
one at every later level, the error bound for the difference uses
one geometric tail. In particular $3\delta_{k+1}\le3\delta_k/G^2$
and $\rho_kt_s\le G^{-2}$ give both stated inequalities.
Lemma~\ref{lem:combine} applies with $\theta_k=\tau_n$ and
$\Delta_k=\delta_k$, even if some levels are skipped. Adding the
final leaves proves the uniform order-two bound for a block.

\subsection{Across the blocks}
For the initial expression of block $n$ put
\begin{equation}
 W_n^0=cb-da+A_n(c\sigma_n-d),\qquad
 J_n=A_n\max(|c|\sigma_n,|d|).
\end{equation}
Except possibly once, the modulus of the last summand in $W_n^0$
is between $0.9J_n$ and $1.1J_n$. Since $J_{n+1}\le J_n/G^2$,
at most one further block satisfies $J_n/4\le|cb-da|\le4J_n$.
Outside these exceptions $|W_n^0|\ge J_n/2$. The whole tail is
bounded by $3A_n\sigma_n\tau_n/G^2$. For example, if $|cb-da|<J_n/4$ then
$|W_n^0|\ge(0.9-0.25)J_n$. If $|cb-da|>4J_n$ the lower bound
is $(4-1.1)J_n$. The first exception concerns cancellation
between $c\sigma_n$ and $d$, and the second concerns cancellation
against the constant $cb-da$. Both comparisons remain valid
when one of $c,d$ is zero.
The same inequality used
after \eqref{eq:child}, with $\sigma_n$ in place of $\rho_k$,
proves \eqref{eq:tail} for each entire remaining block.

In detail, the left side of \eqref{eq:tail} is at most
\begin{equation}
 \frac{3A_n\sigma_n\tau_n}{G^2}\max(|c|,|d|t_s)
 \le \frac{3J_nt_s}{G^2}
 \le\frac{6|W_n^0|t_s}{G^2}.
\end{equation}
Thus \emph{each} ordinary block is already a first-order group.
The size of a block does not occur in this estimate.

Now compare with the zero affine expression. We have
$A_n/2\le z_s\le2A_n$ and $A_{n+1}/\tau_{n+1}=A_n/G^2$.
Lemma~\ref{lem:combine} combines all the order-one blocks at cost
one further order. The two possible exceptional blocks already
have order at most two. This separate step prevents the order
from increasing to three. Lemma~\ref{lem:ann} and
Corollary~\ref{cor:bad} finish the proof of Theorem~\ref{th:ex}.

\subsection{A uniform count of the parts}
It is worth verifying explicitly that repeated appeals to
finite unions have not introduced a dependence on the block
length. Here is one count before the last change of chart.
For a set of quotient values call a part simple if about one
center it has at most one point per distance annulus,
allowing the center. Count a singleton as simple. We use a
second kind of part that has, in each annulus, a union of at
most three simple parts. Centers of those inner parts can
depend on the annulus. A simple part is itself of this second
kind.

In Lemma~\ref{lem:first} there is one simple part for each
region and at most one exceptional point. Simplicity follows
from the separation factor $G$ and the bounds $1/2,5/2$.
Now suppose the groups entering Lemma~\ref{lem:combine}
have at most three simple parts each. The large-leading-term
case of each region is one simple part since $t_s$ are
distinct over the entire enumeration. In the small-leading-term
case each annulus encounters at most one group. Indeed a
distance ratio smaller than two after applying the comparison
constants would require a ratio of nominal scales at most
$2(17/4)/(1/4)=34$, whereas adjacent scale intervals are
separated by at least $G^2$. Thus this case supplies one
part of the second kind. The intermediate case costs at most
three simple parts. Counting both regions and the exceptional
leaf gives at most
\begin{equation}
 2(1+1+3)+1=11
\end{equation}
parts of the second kind. All of these are upper bounds,
so counting the same exceptional point more than once causes
no difficulty.

For a single block at most two comparison paths are used.
Each carries at most eleven parts, and its terminal leaf costs
one more. Thus twenty-four parts suffice. In the global
combination the ordinary blocks have the stronger input
of at most three simple parts each, so the count eleven
applies once more. The two exceptional blocks cost at most
forty-eight additional parts. For the normalized expression
\eqref{eq:fixed} we can therefore use
\begin{equation}
 K_2=59,\qquad K_1=3,\qquad K_0=1.
\end{equation}
In particular none of these counts involves $2^n$ or the
number of comparison groups along a path.

To follow these constants under inversion, on the near region
of Lemma~\ref{lem:ann} the two comparison factors for the
distance can be taken to be $2/3$ and $2$. They follow from
\begin{equation}
 \left|\frac1{u-p}-\frac1{a-p}\right|
 =\frac{|u-a|}{|u-p||a-p|}.
\end{equation}
On the far region the same pair of constants works for comparison
with $1/|u-a|$. Thus any image annulus restricts the original
radius to an interval of ratio at most six, meeting at most
five annuli. The intermediate portion meets at most four.
Each original part has at most two new principal centers, and
the intermediate portion can be retained separately at lower
order. One can consequently run the following finite recursion.
At order zero the cardinality bound is unchanged. At each next
order use two principal parts with at most five unions of the
previous transformed bounds in each annulus. Use four further
unions of previous bounds for the intermediate portion. A
separate singleton covers the old center if necessary. Lower
order parts are allowed at the next order by placing the same
part in a single containing annulus on each bounded restriction,
or by using heredity inside every annulus with any chosen
center. These operations involve fixed numbers at each of
the two stages. Translations and nonzero dilations have the
simpler cost of at most two old annuli per new annulus.
Finally at most one projective value was omitted by the
normalization. This verifies the absolute cover claim even
for a sequence of changes of chart tending to a singular one.
The numerical count $59$ refers to \eqref{eq:fixed} before
these further operations.

\subsection{The three truth values on a single set}
\begin{cor}[Failure of the 2014 equivalence]\label{cor:kp}
In every $D\ge3$, conditions (2) and (3) of \citet[Theorem 1.3]{KP}
can hold together while (1) fails. Theorem 2.8 of \citet{KP} is false
also with complete gaps.
\end{cor}
\begin{proof}
Lemma~\ref{lem:chart} gives the uniform section condition with
order two, constant $1/2$ and an absolute cover size. This proves the negation of (1), with the same parameters even
under the amended gap convention. For each $n$, the directions
of block $n$ give a family with radius cap $2^{-n}$, lengths at
least one and extension factor 12. The lower bound for the
ratio tends to infinity, giving (2). On the extended union the
line and cylinder averages of the original union's indicator
are at least $1/13$ and $1/12$, respectively. Thus for either
operator $T$ and any finite $p\ge1$,
\begin{equation}
 \frac{\|\ T\one_{E_n}\|_{p,\infty}}{|E_n|^{1/p}}
 \ge \frac1{14}\left(\frac{|E_n^*(12)|}{|E_n|}\right)^{1/p}
 \ge c_p(\log(n+1))^{1/p}.
\end{equation}
Here $\|g\|_{p,\infty}=\sup_{\alpha>0}\alpha|\{|g|>\alpha\}|^{1/p}$.
This proves (3) and contradicts the bounds in Theorem 2.8 for
each of its exponents. In particular both $(2)\Rightarrow(1)$
and $(3)\Rightarrow(1)$ fail.
\end{proof}

\section{What fixed projections miss}\label{sec:miss}

\subsection{Allowing every affine recalibration}
Suppose a single observer records $u=L/H$ on a finite collection
of directions. An observer can choose a different origin, unit
and orientation after seeing the preceding bits. The test at
$v$ then has the form
\begin{equation}\label{eq:fixedclass}
 \alpha_v u+\beta_v=\frac{\alpha_vL+\beta_vH}{H}.
\end{equation}
This is the natural fixed-projection test. Taking literally the
same normalized function with the same two output bands at every
vertex would prevent a second split even on the entire real line.
For instance any leaf beginning with $01$ would have to lie in
both disjoint bands. Affine recalibration is necessary to compare
the two criteria on equal terms.

Let $r^{\mathrm{sc}}_\eta(U)$ be the maximum depth, possibly infinite, of the
scalar test on $U\subset\R$, using \eqref{eq:fixedclass} with
input $u\in U$ and the constraints of \eqref{eq:tree}. As before
the empty set has value $-1$. Define
\begin{equation}
 \fixed_\eta(S)=\sup_{L,H}
 r^{\mathrm{sc}}_\eta\big(\{L(u)/H(u):u\in S,\ H(u)\ne0\}\big).
\end{equation}
The supremum includes arbitrary real forms. For nonempty $S$
constant observations give at most depth zero and can be discarded
when looking for a split. Every finite scalar witness lifts by
choosing one original axis per leaf. The chosen axes are distinct,
as their observed values are distinct. All ancestor constraints
continue to hold by \eqref{eq:fixedclass}. In particular
\begin{equation}
 \fixed_\eta(S)\le\rk_\eta(S).
\end{equation}

\subsection{Why a single quotient has little freedom in the example}
In \eqref{eq:fixed} subtract the value of the quotient at $t=0$
for an affine prefix $C_v+D_vt$, assuming $c\ne0$ for illustration.
The residual numerator is
\begin{equation}
 t\left(b+D_v-\frac dc(a+C_v)\right)+e_s .
\end{equation}
At a split the coefficient of $t$ changes by
$\delta_k(\rho_k-d/c)$. The number $d/c$ is fixed. The numbers
$\rho_k$ are lacunary, so $d/c$ can have comparable magnitude
to at most one of them. Once the residual coefficient on a child
dominates its tail, all the many directions on that child separate
as a single geometric list about a center. The sizes of the
different lists then separate at a second scale. The argument for
$c=0$ uses the other endpoint and is included in
Lemma~\ref{lem:first}.
Figure~\ref{fig:slopes} isolates the change of slope at a split.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[paper]
\foreach \x/\lab in {0/Fixed quotient,7.55/Adaptive subtraction}{
\begin{scope}[xshift=\x cm]
\node[font=\small\bfseries] at (3.1,3.55) {\lab};
\draw[->] (0,0)--(6.35,0) node[right] {$t$};
\draw[->] (0,0)--(0,3.1) node[above] {$z$};
\foreach \h/\slope in {.32/.12,1.02/.32}{
\draw[ink!25,line width=5pt] (.35,{\h+.35*\slope})--(5.7,{\h+5.7*\slope});
\foreach \u in {.55,1,1.85,3.3,5.4}
\fill[ink] (\u,{\h+\slope*\u}) circle(1.6pt);}
\ifdim\x cm=0pt
\foreach \h in {.32,1.02}
\draw[fail,dashed,thick] (.35,{\h+.35*.12})--(5.7,{\h+5.7*.12});
\draw[fail,<->] (4.6,1.572)--(4.6,2.492);
\node at (3.1,-.52) {$W_{v1}-W_{v0}=\delta_k(c\rho_k-d)$};
\else
\foreach \h/\slope/\v in {.32/.12/0,1.02/.32/1}{
\draw[valid,thick,->] (.35,{\h+.35*\slope})--(5.85,{\h+5.85*\slope}) node[right] {$D_{v\v}$};}
\node at (3.1,-.52) {$D_{v1}-D_{v0}=\delta_k\rho_k$};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Schematic prefix lines, with slopes exaggerated. For $c\ne0$
the fixed quotient has one cancellation parameter $d/c$. The dashed
lines illustrate matching one slope while missing the other.
The adaptive test subtracts the appropriate affine function on each
child. The quantitative bound on the larger residual is \eqref{eq:child}.}
\label{fig:slopes}
\end{figure}

It is instructive to remove the factor $\rho_k t_s$ from the
digit terms while keeping the block term. Within block $n$ the
single observation $(Z-A_n\sigma_nY)/X$ would give
\begin{equation}
 A_n+\sum_{k=1}^n s_k\delta_k .
\end{equation}
At a prefix one can subtract $A_n+\sum_{l<k}s_l\delta_l$
and divide by $\delta_k$ using an affine recalibration. This reads
the next bit to error at most $3\delta_{k+1}/\delta_k$. The
observer is allowed to choose a new plane for each block, so
this modified example would already have unbounded fixed rank.
The slope corrections are small for a moving line and decisive
for a stationary observation.

\subsection{A scalar tree cannot hide in a uniform annular cover}
For clarity we give the elementary depth estimate here. The
converse, which must find a center without a prescribed cover,
will follow from the selection lemma.

\begin{lem}\label{lem:oneway}
If a family has uniform annular order at most $q$, its scalar
depth at tolerance $\eta$ is uniformly bounded.
\end{lem}
\begin{proof}
Use the following finite-color observation. If the scalar leaves
are covered by $K$ sets of depths at most $d_i$, a tree on their
union has depth at most $\sum_i(d_i+1)-1$. To see this assign
each leaf one color. For a nonempty color the two children cannot
both retain its maximum depth, since their trees would join under
the present scalar root and give a larger monochromatic depth.
Follow a child in which this color drops. No other color increases.
The sum of the depths plus one per color is at least one at a leaf,
and drops by at least one per step.

For order zero at most $K_0$ distinct leaves occur. Suppose the
bound for the preceding order is $d$. Inside a single part with
center $a$ the root test $\alpha u+\beta$ has $\alpha\ne0$.
The child intervals have centers $-\beta/\alpha,(1-\beta)/\alpha$
and radii $\eta/|\alpha|$. The farther center has distance
$D_0\ge1/(2|\alpha|)$ from $a$. Every leaf of that child lies
at distance in
\begin{equation}
 [(1-2\eta)D_0,(1+2\eta)D_0].
\end{equation}
At most $J=2+\ceil{\log_2((1+2\eta)/(1-2\eta))}$ annuli occur.
The color observation bounds that child's depth by $J(d+1)-1$.
Both children of a full tree have the same remaining depth.
The parent thus has depth at most $J(d+1)$. Combining at most
$K_q$ parts gives the bound $K_q(J(d+1)+1)-1$.
\end{proof}

For the example, the proof of Section~\ref{sec:example} gives
uniform annular order for the entire quotients. Hence the fixed
depth is bounded. The prefix tests on the very same leaves give
arbitrary adaptive depth with $h=X$. This is a geometric
separation independent of any norm estimate. Section~\ref{sec:complete}
will identify the exact analytic significance of this comparison.

\section{Adaptive projective trees}\label{sec:trees}

\subsection{An affine description of a projective test}
Let $V$ be the linear span of the representatives. For fixed
$h\ne0$ put $P_h(u)=u/h(u)$ on the complement of the kernel.
The image lies in $\{h=1\}$. Choose $x_0$ there and write
$x=x_0+y$, $y\in\ker h$. Every affine function $c+\xi(y)$ on
this hyperplane extends to a linear form on $V$ by
\begin{equation}
 \ell(u)=c h(u)+\xi(u-h(u)x_0).
\end{equation}
This formula gives $\ell(u)/h(u)=c+\xi(P_h(u)-x_0)$.
The two child slabs in the chart therefore have half-width
$\eta/\|\xi\|$ and center-plane separation $1/\|\xi\|$ whenever
both children are occupied. There is no absolute width restriction.
For $\xi=0$ two nonempty children are impossible.

A finite witness for depth $n$ is a list of $2^n$ axes, a common
form, and $2^n-1$ affine tests in this chart. At level $j$ there
are $2^j$ tests, each used on $2^{n-j}$ leaves. Hence there are
$n2^n$ scalar constraints. This count matters in perturbations.
Only the finitely many constraints on descendants have to be
stable. A bound on the forms on the entire sphere would impose
a different condition.

\subsection{Local operations on witnesses}
Deleting the last levels of a tree permits choosing one
representative descendant at each new leaf. All retained
inequalities remain true. Restricting to a descendant of a
vertex gives a tree with the original denominator. Conversely
suppose $A_0,A_1$ each support depth $j$ with denominator $h$
and a form $g$ satisfies
\begin{equation}
 |g(u)/h(u)-i|\le\eta\qquad(u\in A_i,\ i=0,1).
\end{equation}
Join the two trees under $g$, renaming the old vertices by
prefixing the appropriate bit. The new constraint holds by the
display, and the former constraints are unchanged. In this step
the denominators in the two subtrees must agree. Having a large
value of $\rk(A_i)$ alone gives no such agreement.

For an arbitrary set the identity
\begin{equation}
 r_h(S)=\sup_{T\subset S,\ |T|<\infty}r_h(T)
\end{equation}
follows by taking the leaves. If the left side is a finite
nonnegative integer, the supremum is attained. For a finite list
of denominators with finite ranks we may consequently take a
single finite union of witnesses which retains all their ranks.
If $S$ spans $V$, adjoining any basis from $S$ makes this union
spanning. There is no limiting argument over a space of tests in
this observation.

\subsection{A coloring inequality}
For a fixed denominator set $w_h(S)=1+r_h(S)$.
\begin{lem}\label{lem:union}
For any $S_1,S_2$ one has
$w_h(S_1\cup S_2)\le w_h(S_1)+w_h(S_2)$.
\end{lem}
\begin{proof}
Color the leaves of a finite witnessing tree by membership, breaking
ties arbitrarily. We prove that the sum of the two weights on the
colored leaf sets is at least the depth plus one. This holds at a
leaf. Choose a nonempty color. In at least one child its weight
drops, since otherwise deepest trees of that color from the two
children could be joined using the given root. In that child the
other color's weight cannot increase. Apply induction there.
\end{proof}

For example a union of $k$ sets of global ranks at most $R_i$
has global rank at most $\sum_i(R_i+1)-1$. Take the supremum
in $h$ only after applying the fixed-denominator inequality.
Another useful consequence is that a partition into $B$ colors
of a depth-$q$ witness leaves at least one class of weight at
least $\ceil{(q+1)/B}$. That class may require different test
forms to attain its rank. The leaf set and the common denominator
are what we retain.

\subsection{Uniform separation at a prescribed precision}
The probability calculation below will use an arc margin of size
$1/(100n)$. A fixed geometric tolerance does not immediately give
a margin this small. Cutting all the ancestor bands into finer
bands simultaneously would cause a large loss and would require
checking that the same branches survive all the cuts. Instead we
refine the root first and restart the argument in its two children.

\begin{lem}[Precision]\label{lem:precision}
For $0<\eta'<\eta<1/2$ a sufficiently deep tree at tolerance $\eta$
contains leaf subsets supporting a tree of any prescribed depth $n$
at tolerance $\eta'$ with the same denominator.
\end{lem}
\begin{proof}
Divide each root band into at most $B$ intervals of length at most
$\eta'(1-2\eta)$, choosing $B$ uniformly. In each child of depth
$q$, one interval retains weight at least $(q+1)/B$ by
Lemma~\ref{lem:union}. The two selected midpoints differ by at least
$1-2\eta$. Translate and rescale the root test to send them to zero
and one. The new errors are at most $\eta'/2$. Recurse on the
retained sets with the old tolerance before refining their roots.
Starting with $H_0=0$, $H_{j+1}=B(H_j+1)$ suffices for depth $j+1$.
In particular we can request precision depending on the target depth.
\end{proof}

\begin{rem}[The recursion with integer bounds]\label{rem:precision}
Take $B=\max(1,\ceil{2\eta/(\eta'(1-2\eta))})$.
Given a tree of depth $H_{j+1}$, the children have weight at
least $H_{j+1}$, so one band in each has weight at least
$H_j+1$. Let $m_0,m_1$ be their midpoints. The replacement
numerator is precisely
\begin{equation}
 \widetilde\ell=\frac{\ell-m_0h}{m_1-m_0}.
\end{equation}
For a retained leaf in class $i$ the error equals
$|\ell/h-m_i|/|m_1-m_0|\le\eta'/2$. Any selection made further
down the tree stays in this band. Induction at the old tolerance
on each of the two retained sets therefore gives a new full
tree with all ancestral errors controlled. If $\eta'\ge\eta$
one can simply keep a truncation of the old tree.
\end{rem}

For $B>1$ the sufficient depth is
$H_n=B+B^2+\cdots+B^n$ and for $B=1$ it is $n$.
In particular finite rank at one positive tolerance below $1/2$
implies finite rank at every such tolerance. The estimates for
different tolerances need not be numerically close. When
$\eta'=1/(400n)$ the choice is exactly $B_n$ in
Theorem~\ref{th:real} if refinement is needed. We choose a new
source tree for each $n$. No assertion about a single infinite
tree supporting a decreasing sequence of tolerances is needed.

\begin{rem}[Why refinement uses depth]
A large color class need not retain a deep tree. For instance,
$U_N=\{2^{-j}:1\le j\le N\}$ has one point per dyadic annulus
about zero, so Lemma~\ref{lem:oneway} bounds its scalar depth
independently of $N$. For two refined levels, $H_2=B(B+1)$
guarantees weight at least $B+1$ on each selected side. Each
side then contains a depth-$B$ tree, whose two children have
enough weight to retain a point after the next partition.
All four points still obey the first test because it held
throughout the selected classes.
\end{rem}

\section{Structural decomposition of direction sets}\label{sec:odd}

\subsection{The geometric problem behind a cut}
The localization inequality gives a bound in terms of the worst
slice over all pairs of coordinates. One must control a countable
collection of slices, and one bad pair suffices to prevent the
argument. The following strategy constructs the coordinate forms
one at a time. Given the old forms, look for a new one such that
no thin relative interval in any new ratio can still carry all
the complexity. A ratio near zero is treated at its own scale.
Exactly zero is treated by lowering the dimension.

Why should a single direction of measurement accomplish this for
several old forms? For one denominator, a subset that still carries
the full depth is an obstruction to induction. If two such
obstructions have very narrow and far apart images, the resulting
separation supplies a new root. Hence the narrowest images have
to remain close together relative to their widths. What remains
is to choose where they cluster. Centering a different statistic
for each old form leads to simultaneous scalar equations on the
sphere of possible new forms.

We turn to the converse estimate in Theorem~\ref{th:char}.
Fix an $m$-dimensional real space $V$ and a set $S$ of nonzero
vectors. Suppose $h_1,\ldots,h_k$ are nonvanishing on $S$,
$1\le k<m$. The following selection principle will be used on
finite subsets carrying the full ranks of $S$.

\subsection{An odd map of the dual sphere}
\begin{lem}[Simultaneous selection]\label{lem:odd}
Let $\mathcal H$ be a collection of finite spanning subsets of $S$.
Suppose that for each $i$ there are no $T_0,T_1\in\mathcal H$
and $\ell\in V^*$ satisfying
\begin{equation}
 |\ell(u)/h_i(u)-j|\le\eta\qquad(u\in T_j,\ j=0,1).
\end{equation}
There is a single $g\ne0$ in $V^*$ such that for all $i$, $a\ne0$
and $T\in\mathcal H$,
\begin{equation}\label{eq:avoid}
 T\not\subset\{u: |g(u)/h_i(u)-a|<\eta|a|/16\}.
\end{equation}
Consequently each annulus $r\le|g/h_i|\le2r$, $r>0$, is covered
on $S$ by at most $2\lceil128/\eta\rceil$ subsets containing
no member of $\mathcal H$.
\end{lem}
\begin{proof}
First let $\mathcal H$ be finite and nonempty. Choose a Euclidean
norm on $V^*$ and vary $g$ on its unit sphere. For fixed $i$ let
$z_T$ and $w_T$ be the midpoint and length of the smallest closed
interval containing the values of $g/h_i$ on $T$. These are
continuous, respectively odd and even, functions of $g$.
Write $w=\min_T w_T$. When $w>0$ define
\begin{equation}
 F_i(g)=\frac{\sum_T(2w-w_T)_+z_T}{\sum_T(2w-w_T)_+}.
\end{equation}

A minimizing set has positive weight. Choosing just one minimizing
interval could give a discontinuous statistic when two widths
cross. In the displayed formula each interval is admitted
continuously as its width falls below twice the minimum. Every
admitted interval is still sufficiently narrow for a separation
argument. In particular the sum in the denominator is at least
$w$, and changing $g$ to $-g$ leaves every weight unchanged.
 If $w=0$, some spanning set
has constant quotient $b$, forcing $g=b h_i$ on $V$. All midpoints
then equal $b$. Setting $F_i(g)=b$ extends the function continuously,
since every nearby weighted mean lies between the smallest and
largest nearby midpoints. This extension is odd.

For the extension at a zero width, the useful estimate is
\begin{equation}
 |F_i(g')-b|\le\max_{T\in\mathcal H}|z_T(g')-b|.
\end{equation}
The right side tends to zero, because the family is finite.
Spanning is used exactly in the deduction that all the limiting
midpoints agree. It would not follow from constancy on a proper
subspace.

By the odd-map form of the Borsuk--Ulam theorem (see \citep{BU}), the
map $(F_1,\ldots,F_k):S^{m-1}\to\R^k$ has a zero. Indeed one may pad the target with $m-1-k$ zeros and use
the assertion that a continuous map into $\R^{m-1}$ has equal
values at two antipodes. Oddness then forces both values to vanish.
At that zero
every minimum width is positive, since a constant quotient on a
spanning set would be nonzero. If \eqref{eq:avoid} failed for $T_0$,
then $w<\eta|a|/8$. Every positively weighted interval has length
less than $\eta|a|/4$. At least one such interval, say for $T_1$,
has midpoint $z$ with $az\le0$, since the weighted mean vanishes.
The form
\begin{equation}
 \ell=(g-a h_i)/(z-a)
\end{equation}
has quotient by $h_i$ within $\eta/16$ of zero on $T_0$ and within
$\eta/8$ of one on $T_1$, because $|z-a|\ge|a|$.
For $u\in T_0$ the deviation is bounded by
\begin{equation}
 \frac{|g(u)/h_i(u)-a|}{|z-a|}
 <\frac{\eta|a|}{16|z-a|}.
\end{equation}
For $u\in T_1$ we subtract one and the numerator becomes
$g(u)/h_i(u)-z$, of modulus at most half the interval width.
The two estimates hold regardless of the sign of $a$. In
particular the two sets would have to be disjoint, even though
disjointness was never assumed. This contradicts the hypothesis.

For an arbitrary collection each condition \eqref{eq:avoid} is
closed on the unit sphere, by finiteness of $T$ and strictness of
the inequality inside the braces. More precisely the allowed set for one triple $(i,a,T)$
is the inverse image of $[\eta |a|/16,\infty)$ under
$g\mapsto\max_{u\in T}|g(u)/h_i(u)-a|$. A finite list of such
conditions involves only a finite list of spanning sets, to
which the argument just given applies for all $a$ simultaneously.
The finite intersection property
gives the conclusion, with the empty collection immediate. Finally
divide each of $[r,2r]$ and $[-2r,-r]$ into $\lceil128/\eta\rceil$
equal intervals. Each is contained in the forbidden open interval
about its midpoint, proving the covering statement.
\end{proof}

\subsection{Keeping all ranks in the witness}
\begin{cor}[Rank reduction]\label{cor:drop}
Suppose $S$ spans $V$ and all $r_{h_i}(S)$ are finite. One can
choose $g\ne0$ so that each annulus in Lemma~\ref{lem:odd} is
covered by the stated number of subsets $U$ satisfying
\begin{equation}
 \spn U\ne V\quad\text{or}\quad
 r_{h_i}(U)<r_{h_i}(S)\ \text{for at least one }i.
\end{equation}
\end{cor}
\begin{proof}
Take all finite spanning sets retaining every rank as $\mathcal H$.
If two of these sets were separated for $h_i$, join their witnessing
trees of depth $r_{h_i}(S)$ below the separating root. This is a
legal tree with the same denominator throughout, a contradiction.
A subset spanning $V$ and retaining all ranks contains a member of
$\mathcal H$, by taking the union of a basis and the leaves of
one finite witness for each rank. Apply Lemma~\ref{lem:odd}.
\end{proof}

\subsection{From finite rank to simultaneous dyadic cuts}\label{sec:decomp}

We formalize the geometric information required by the analytic
estimate. Throughout, a direction set can be represented by any
collection of nonzero vectors. A bound on complexity may be
inherited by any subset, keeping the ambient subspaces of the
original construction.

\begin{defn}\label{def:cost}
The empty set and a single axis have complexity zero. A bound $b+1$
is permitted for a union of two sets of complexity at most $b$.
It is also permitted for $S\subset V$ if $\dim V=m\ge2$ and there
is a basis $h_1,\ldots,h_m$ of $V^*$ for which every coordinate
zero set on $S$ and each of the following slices has complexity
at most $b$:
\begin{equation}
 S_{ij,l}=\{u\in S:h_i(u)\ne0,\quad
 2^l<|h_j(u)/h_i(u)|\le2^{l+1}\},\qquad i<j,\ l\in\Z .
\end{equation}
Complexity is the least bound obtained by these rules, or infinity
if there is none.
\end{defn}

The same basis is used for every pair at a given step. A union of
$N$ pieces of complexity at most $b$ costs at most
$b+\lceil\log_2 N\rceil$ for $N\ge1$. Closed annuli and reciprocal
ratios can be treated by at most two adjacent slices per dyadic
scale. In particular an interval of ratio $K\ge1$ away from zero
costs at most $2+\lceil\log_2 K\rceil$ slices regardless of position.

The rule applies to coordinate forms on a containing subspace.
For instance, restricting a decomposition to a subset might
make two coordinates proportional on that subset. The same basis
on the original space can be retained. This proves heredity
by induction on the depth of the construction. A linear isomorphism
also preserves complexity by transporting the basis on each space
by its inverse. We will use heredity to pass from estimates for
all of a slice to estimates for pieces cut out at later steps.

\subsection{The three induction parameters}
In this section the suppressed tolerance of the ranks is a fixed
$\eta\in(0,1/2)$. All bounds below allow dependence on $\eta$.
\begin{prop}\label{prop:cost}
For fixed $D$ and $R\ge0$, every set in $\R^D$ with $\rk(S)\le R$
has complexity bounded in terms of $D,R,\eta$ alone.
\end{prop}
\begin{proof}
Induct on $m=\dim\spn S$. The result is immediate for $m\le1$.
Let $V=\spn S$ and assume a uniform bound for every proper
subspace. Any form on $V$ extends to the ambient space, so the
same rank bound is available at this step.

Suppose $k$ independent forms $h_1,\ldots,h_k$ on $V$ are nonzero
everywhere on $S$ and all their pair slices have complexity at most
$b$. We claim a bound depending only on $D,R,m,k,b$ and
\begin{equation}
 s=\sum_{i=1}^k r_{h_i}(S).
\end{equation}
We prove the claim by descending induction in $k$ starting at $m$,
and for fixed $k$ by ascending induction in $s$. Each statement
for a larger $k$ is available for \emph{every} finite input $b$.
For $k=m$ apply Definition~\ref{def:cost}.

\par\smallskip\noindent\textit{Subsets already covered by induction.}
Let $k<m$. Call a subset small if its span is proper or at least
one of the $k$ ranks drops. All small subsets have a common
complexity bound $b_0$. Indeed a spanning small subset inherits
the same slice bounds and its sum of ranks decreases strictly by
monotonicity. If $s=0$ only proper spans occur. The outer induction
covers those. By Corollary~\ref{cor:drop} a single form $g\ne0$
makes every annulus $r\le |g/h_i|\le2r$ a bounded union of small
pieces. Write $b_1$ for the resulting uniform bound.

\par\smallskip\noindent\textit{Adding a coordinate.}
If $g$ is independent of the old forms, remove its zero set by
the dimension induction. If the remainder still spans $V$, apply
the statement for $k+1$ with bound $\max(b,b_1)$ and rank sum
at most $(k+1)R$. Otherwise use the dimension induction again.
Take the union of the two parts.

\par\smallskip\noindent\textit{Finishing with a dependent form.}
If $g=\sum_i a_i h_i$, choose at each point a largest term in
absolute value, say $|a_i h_i|$. It is positive. If another term
is at least $1/(2k)$ times as large, then
\begin{equation}
 \frac{|a_i|}{2k|a_j|}\le |h_j/h_i|\le\frac{|a_i|}{|a_j|}.
\end{equation}
This costs boundedly many old slices for each pair. Otherwise
the remaining terms have sum of moduli less than half the largest,
so $|a_i|/2\le |g/h_i|\le2|a_i|$. Two new annuli suffice for
each $i$. There are boundedly many pairs, and the position of
each interval is immaterial. This closes both inner inductions.

To check the latter cover, put $M=|a_i h_i(u)|$ at the
chosen point. The strict alternative gives
\begin{equation}
 \abs{g(u)-a_i h_i(u)}\le\sum_{j\ne i}|a_jh_j(u)|
 <\frac{k-1}{2k}M\le M/2
\end{equation}
when $k\ge2$ (for $k=1$ the sum is zero).
In the comparable case both coefficients used in a denominator
are nonzero. If their order is reversed in the basis take the
reciprocal interval. It still has ratio $2k$ between its endpoints.
Taking all possible choices of a largest term avoids any need for
a distinguished measurable tie breaking rule.

\par\smallskip\noindent\textit{Starting the construction.}
Finally choose any nonzero form $h_1$ on $V$. Its zero set has
lower dimension. On the complement use the claim with $k=1$ and
no pair assumptions if it spans, and the dimension induction
otherwise. This completes the proof.
\end{proof}

Figure~\ref{fig:select} summarizes how a common zero of the odd map
leads to a terminating induction.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[paper]
\node[font=\small\bfseries] at (3,3.4) {One form for every ratio};
\draw[->] (0,1.8)--(6.45,1.8) node[right] {$g/h_i$};
\fill[fail!15] (4,1.38) rectangle (5.1,2.22);
\draw[fail,thick] (4,1.38)--(4,2.22) (5.1,1.38)--(5.1,2.22);
\draw[<->,fail] (4,2.4)--node[above] {$\eta |a|/8$} (5.1,2.4);
\draw (1,1.69)--(1,1.91) node[below=7pt] {$0$};
\node at (4.55,1.08) {$a$};
\fill[valid] (2.5,1.8) circle(2pt);
\node[align=center] at (3,.2) {$F_i(g)=0$ for all $i$\\Every witness escapes the open band.};
\node[tagbox] (g) at (11,3.2) {Select $g$};
\node[tagbox] (dep) at (9,1.8) {Dependent};
\node[tagbox] (ind) at (13,1.8) {Independent};
\draw[good] (g)--(dep);\draw[good] (g)--(ind);
\node[align=center] (stop) at (9,.35) {Old slices or\\smaller $s$ or $m$};
\node[align=center] (next) at (13,.35) {Increase $k$ or\\decrease $m$};
\draw[good] (dep)--(stop);\draw[good] (ind)--(next);
\end{tikzpicture}
\caption{Simultaneous selection and the induction of Proposition~\ref{prop:cost}.
The dot represents a value outside the forbidden band for one witness.
New annuli are controlled using smaller span or smaller rank sum
before the independent case adds a coordinate. The ordered triple
$(m,m-k,s)$ decreases lexicographically in recursive calls.}
\label{fig:select}
\end{figure}

\subsection{Remarks on the selection and induction}
A test $h_j/h_i-\alpha$ has numerator $h_j-\alpha h_i$.
Choosing such numerators independently for each pair need not
produce the coordinate ratios of a single basis. The selection
lemma starts with a list of forms whose pair estimates are already
known. It produces the same $g$ for every new pair, and none of
the old pairs changes. Even a linear dependence is useful, since
it gives a bounded cover by controlled slices. This is the reason
for retaining the dependent case in Proposition~\ref{prop:cost}.

\begin{rem}[Explicit recursion for the constants]\label{sec:costrec}
It is useful to check separately that a large input slice
complexity cannot reenter a circular estimate. Take $R$ integral,
rounding up if needed. Define $J(N)=\ceil{\log_2\max(1,N)}$
and $P_\eta=2\ceil{128/\eta}$. Let $C_{m-1}$ already bound
complexity in dimensions at most $m-1$, with $C_1=0$.
Write $F_k(b,s)$ for a sufficient bound at dimension $m$ with
rank sum at most $s$. The following formulas are deliberately
generous. Start with $F_m(b,s)=b+1$ for every $b,s$. Having
defined $F_{k+1}$ in full, put
\begin{equation}
 U=\begin{cases}
 C_{m-1}&s=0,\\
 \max(C_{m-1},F_k(b,s-1))&s>0,
 \end{cases}
 \qquad V_1=U+J(P_\eta),\qquad b'=\max(b,V_1).
\end{equation}
Here $U$ covers small sets and $V_1$ covers new annuli.
For a dependent choice the number of pieces needed is at most
\begin{equation}
 Q_k=k(k-1)(2+\ceil{\log_2(2k)})+2k .
\end{equation}
This counts the ordered pairs of comparable terms and the two
annuli for each dominating term. A sufficient recursion is
\begin{equation}
\begin{aligned}
 F_k(b,s)=\max\big\{&
 b'+J(Q_k),\quad 1+C_{m-1},\\
 &1+F_{k+1}(b',(k+1)R),\quad U\big\}.
\end{aligned}
\end{equation}
The last term allows smaller sums without a further choice.
One may set
\begin{equation}
 C_m=1+\max\{C_{m-1},F_1(0,R)\}.
\end{equation}
Every call at the same $k$ reduces $s$ while retaining $b$.
Every call with a potentially larger $b'$ increases $k$ and
uses a previously completed family of bounds. The zero set
contribution at the starting step accounts for the final one.
Thus $C_D$ is finite independently of the number of directions,
the coefficients of the selected forms and the number of
nonempty dyadic intervals.

\end{rem}
\par\smallskip\noindent\textit{A two-dimensional check.}
In dimension two there is only one old form before a basis is
complete. A spanning full-rank witness exists. A multiple of
the old form would take a constant nonzero quotient on that
witness, violating \eqref{eq:avoid}. Thus the selected form
must be independent. In the chart $(1,u)$ its quotient is
$A+Bu$ with $B\ne0$. This is precisely the choice of a single
center for all distance annuli about $-A/B$. In three dimensions
one may reach two denominators. A linear combination of those
denominators can be nonconstant relative to both of them.
The dependent branch of the induction is needed from this point
onward. It is also where merely finding one good projection
would no longer suffice.

\par\smallskip\noindent\textit{What the topological argument selects.}
We describe a useful affine consequence of Lemma~\ref{lem:odd}
and the limits of the selection. Let $\mathcal E$ be a nonempty
collection of finite, affinely spanning subsets of $\R^{m-1}$.
Suppose no pair of members can be mapped into $[-\eta,\eta]$
and $[1-\eta,1+\eta]$ respectively by a single affine function.
Then there exists a nonconstant affine function $f$ for which
every interval
\begin{equation}
 I_T=[\min_{u\in T}f(u),\max_{u\in T}f(u)],\qquad T\in\mathcal E,
\end{equation}
obeys
\begin{equation}\label{eq:relative}
 \dist(0,I_T)\le\frac8\eta |I_T|.
\end{equation}
Indeed lift to $(1,u)$ and take the first coordinate as the sole
denominator. Affine spanning becomes linear spanning. The selected
form restricts to $f$. A constant restriction could not vanish,
since the form is nonzero. A constant nonzero restriction violates
\eqref{eq:avoid} for that constant. If the midpoint $a$ of
$I_T$ is nonzero, \eqref{eq:avoid} yields
$|I_T|/2\ge\eta|a|/16$. Since the distance to the interval is
at most $|a|$, this gives \eqref{eq:relative}. For midpoint
zero the conclusion holds automatically.

If all convex hulls intersect pairwise, there is a simpler
argument in this special case. Under any nonconstant affine
observation the image intervals intersect pairwise, so their
total intersection is nonempty. To see the infinite-family
assertion, intersect all intervals with one fixed compact member
and use the finite intersection property for intervals.
A translation of the observation makes every interval pass
through zero. The absence of a separating pair of narrow slabs
allows disjoint convex hulls, so the relative-width estimate
is useful in greater generality. When several denominators occur,
the translations of the different observations cannot be chosen
independently. This is the additional constraint addressed by
the vector of odd functions.

\par\smallskip\noindent\textit{Testing the hypotheses of the selection lemma.}
The inequality $k<m$ enters through the dimension of the
sphere. If $m=k=1$, take $S=\{1\}$ and $h_1(u)=u$ with
$\mathcal H=\{S\}$. A point cannot have two separated values
at once. But every nonzero $g$ has a nonzero constant quotient
on $S$, violating \eqref{eq:avoid}. This example explains why
the decomposition stops at a full basis and uses the slice
rule at that stage.

Spanning enters the continuity argument.
Take $m=2$, $k=1$, $h(x,y)=x$ and a family consisting of the
singletons $\{(1,0)\}$ and $\{(1,1)\}$. Here the two singletons
can be separated, so simply deleting the spanning condition
would require reexamining the hypothesis as well. A more direct
test of the continuity issue uses these two singletons alone
in the proposed formula for $F_1$. For $g(x,y)=y$ both widths
are zero while the midpoints are zero and one. There is no
common value defining the proposed extension. This identifies
the precise place in the proof where the spanning reduction is
used. In the application we can impose it because all subsets
with deficient span are already under the induction hypothesis.

Finally, finiteness of the witness sets makes each forbidden
condition open in $g$. A strict inequality holding at every
point of an infinite set may have no positive uniform slack.
Passing first to a basis and finitely many realized ranks
removes that issue. This is why the compactness argument takes
place on the sphere of forms rather than on a space of
possibly nonclosed subsets of the direction set.

\section{From adaptive trees to Kakeya-type sets}\label{sec:path}

\subsection{What the geometric construction must preserve}
We prove Theorem~\ref{th:real}. Fix $n\ge2$ throughout the construction.
All choices involving a limiting process will be made at this fixed
$n$. Our immediate goal is to find two bounded open sets $E,F$
in a suitable linear coordinate system. The inequality we seek is
\begin{equation}\label{eq:output}
 |F|\ge c\log(n+1)|E|>0 .
\end{equation}
For each point of $F$ one entire segment in an allowed direction
must lie in $E$, and the point must lie strictly inside its
twelvefold extension along the supporting line. The two sets
play different roles. We control the cost by an upper bound
on the whole of $E$, which may be larger than the union of the
segments. We control the gain by a lower bound on $F$, which
may be smaller than the union of the extensions. Selecting
finitely many tubes will preserve these two inequalities in the
needed directions.

For this purpose a lower bound on the number of admissible
segments through a typical point is unnecessary. We will compute
the probability that there exists at least one choice of a
direction. At early times this event is common, and at later
times it becomes rare. A line starting with one witnessing
choice at an early time continues to see that same choice at
all the required later times.

\subsection{Normalization and the common time variable}
By Lemma~\ref{lem:precision} and Remark~\ref{rem:precision} we
may use a tree of depth $n$ satisfying \eqref{eq:tree} with
error at most $1/(400n)$. Denote its internal vertices by
$\mathcal V$, so that $|\mathcal V|=2^n-1$. Complete $h$ to an
invertible linear coordinate system $T$ on $\R^D$. Write
\begin{equation}
 T\omega_s/h(\omega_s)=(1,w_s),\qquad
 \ell_v(T^{-1}(x,y))=a_v x+\xi_v^0\cdot y.
\end{equation}
The vector $w_s$ is finite because $h$ does not vanish on a leaf.
Its norm can be very large. For every $s$ extending $v\iota$ we have
\begin{equation}
 |a_v+\xi_v^0\cdot w_s-\iota|\le 1/(400n).
\end{equation}
In particular on the line $\tau\mapsto (x+\tau,y+\tau w_s)$
all the tests on the path are functions of the same time $\tau$.
If a different denominator were specified at each vertex,
normalizing the directions for one test could change the time
scale in another. The following construction uses the uniform
speed in the first coordinate at every vertex simultaneously.

\subsection{Removing exact resonances}
The number of requested phases can be much greater than the
number of transverse variables. The requisite independence is
over the integers. Let
\begin{equation}
 W=\max_s\|w_s\|_2,\qquad
 \mathcal U=\prod_{v\in\mathcal V}
 B\left(\xi_v^0,\frac{1}{400n(1+W)}\right).
\end{equation}
For a nonzero $k\in\Z^{\mathcal V}$ the equation
$\sum_v k_v\xi_v=0$ defines a proper linear subspace of the
product. Indeed one of the variables has a nonzero coefficient
and can be solved for when all others are prescribed. That
subspace has Lebesgue measure zero. The union over $k\ne0$
has measure zero whereas $\mathcal U$ has positive measure.
Choose one tuple outside this union. Then
\begin{align}
 \sum_v k_v\xi_v&\ne0\quad (0\ne k\in\Z^{\mathcal V}),\label{eq:nonres}\\
 |a_v+\xi_v\cdot w_s-\iota|&\le\epsilon,\qquad
 \epsilon=\frac1{100n},\quad s\text{ extending }v\iota.
 \label{eq:speed}
\end{align}
For the second estimate the perturbation costs at most
$W/(400n(1+W))$, in addition to the original error. Set
\begin{equation}
 \phi_v(x,y)=a_vx+\xi_v\cdot y\pmod1.
\end{equation}
We shall not need a lower bound on the nonzero frequencies in
\eqref{eq:nonres}. The side length of the eventual box is allowed
to depend on the tuple.

\subsection{The independent model and its exact recursion}
Let $U=(U_v)_{v\in\mathcal V}$ be the coordinate functions on
the product torus $\T^{\mathcal V}$ with normalized Haar measure.
For $0\le e<1/4$ put
\begin{equation}
 I_0^e=(e,1/2-e),\qquad I_1^e=(1/2+e,1-e).
\end{equation}
For a fixed real $x$, edge $\iota$ at vertex $v$ is open when
$U_v-\iota x\in I_\iota^e$ on the circle. For a word $s$ put
$v_k=s_1\cdots s_{k-1}$, with $v_1$ the empty prefix.
The event that at least one leaf is accessible is
\begin{equation}
 \mathcal A_e(x)=\bigcup_{|s|=n}\bigcap_{k=1}^n
 \{U:U_{v_k}-s_kx\in I_{s_k}^e\}.
\end{equation}
It is an open set. Its boundary is contained in the finite union
of coordinate hyperplanes where one of the arc tests is at an
endpoint. This will allow convergence of probabilities although
the test functions are indicators.

\begin{lem}[Survival at a vertex]\label{lem:survive}
Let $A,B$ denote survival probabilities in the two child
subtrees, starting just after the corresponding edges. Then
the survival probability at the parent is
\begin{equation}\label{eq:parent}
 (1/2-2e)(A+B)-q_e(x)AB,\qquad
 q_e(x)=|I_0^e\cap(x+I_1^e)|.
\end{equation}
For $0<x<1/2$ one has $q_0(x)=x$ and $0\le q_e(x)\le x$.
\end{lem}
\begin{proof}
Let $G_\iota$ be the event that edge $\iota$ is open, and let $B_\iota$
be survival in the subtree below it. The events $B_0,B_1$
depend on disjoint coordinates and both are independent of
the pair $(G_0,G_1)$. Thus
\begin{equation}
\begin{aligned}
 \Pr(G_0\cap B_0)&=(1/2-2e)A,\\
 \Pr(G_1\cap B_1)&=(1/2-2e)B,\\
 \Pr(G_0\cap G_1\cap B_0\cap B_1)&=q_e(x)AB.
\end{aligned}
\end{equation}
Inclusion and exclusion gives \eqref{eq:parent}. Modulo one,
$x+(1/2,1)$ intersects $(0,1/2)$ in $(0,x)$ up to endpoints.
Shortening the arcs can only decrease this intersection.
\end{proof}

The two edge indicators share the same variable. Treating them
as independent would replace $q_0(x)$ by $1/4$ throughout the
construction and erase the difference between the two time
intervals. The negative product term records how often two
continuations are available at a single point. At a given mean
number of open edges, a larger overlap leaves more points with
no continuation.

\begin{rem}[Counting paths and measuring their union]
For full arcs the number of open edges takes the values $0,1,2$
with probabilities $x,1-2x,x$. Given $Z_j$ accessible vertices,
independence of the fresh coordinates gives conditional mean
$Z_j$ and variance $2xZ_j$ for $Z_{j+1}$. Thus $\mathbb E Z_j=1$
and $\mathbb E Z_n^2=1+2nx$. Cauchy--Schwarz and
$p_{j+1}=p_j-xp_j^2$ give
$(1+2nx)^{-1}\le p_n=\Pr(Z_n>0)\le(1+nx)^{-1}$.
The transition at $x\sim1/n$ is invisible in the mean.
For shortened arcs we account for the endpoint loss along surviving
paths, since summing the loss over all vertices costs $O(2^n\epsilon)$.
\end{rem}

\subsection{The later interval and the cost of the input}
Take $J_E=(1/4,3/8)$ and use $e=0$. Because $q_0(x)\le1/2$,
\eqref{eq:parent} is nondecreasing in each child probability
on the unit square. If both are bounded by $u$, then the
parent probability is at most $u-u^2/4$ for $x\in J_E$.
A node with no remaining edge has probability one. Consequently
the upper bounds $u_0=1$, $u_{j+1}=u_j-u_j^2/4$ apply at every
height. Inverting gives
\begin{equation}
 \frac1{u_{j+1}}-\frac1{u_j}
 =\frac{1}{4(1-u_j/4)}\ge\frac14 .
\end{equation}
After $n$ steps and integration over $J_E$,
\begin{equation}\label{eq:inmass}
 0<\mu_E:=\int_{J_E}\Pr(\mathcal A_0(x))\dd x
 \le \frac18\frac4{n+4}=\frac1{2(n+4)}.
\end{equation}
Positivity follows already by prescribing a single path,
which has probability $2^{-n}$. This small upper bound for
the union is the only overlap estimate needed on the input side.

\subsection{The earlier interval and the gain}
Let $J_F=(0,1/16)$ and use $e=\epsilon$. The loss of length
at each end provides a margin for motion along lines. Since
$1/2-2\epsilon-q_\epsilon(x)>0$ on $J_F$, the parent probability
is again increasing in both inputs. Put $a=1-4\epsilon$.
The following lower recursion uses the weaker bound
$q_\epsilon(x)\le2x$:
\begin{equation}
 l_0=1,\qquad l_{j+1}=al_j-2xl_j^2.
\end{equation}
Here $a\ge0.98$ and $2x<1/8$, so $0<l_j\le1$ at every step.
The derivative of $u\mapsto au-2xu^2$ is at least $a-4x>0$
on $[0,1]$. Direct division yields
\begin{equation}
\begin{aligned}
 \frac1{l_{j+1}}&=\frac{a^{-1}}{l_j}
                 +\frac{2x}{a(a-2xl_j)}\\
 &\le \frac{a^{-1}}{l_j}+4x .
\end{aligned}
\end{equation}
Bernoulli's inequality gives $a^n\ge1-4n\epsilon=24/25$.
In particular $a^{-j}<2$ for $0\le j\le n$, whence
\begin{equation}
 l_n^{-1}\le a^{-n}+4x\sum_{j=0}^{n-1}a^{-j}
 \le2+8nx .
\end{equation}
It follows that
\begin{equation}\label{eq:outmass}
 \mu_F:=\int_{J_F}\Pr(\mathcal A_\epsilon(x))\dd x
 \ge\int_0^{1/16}\frac{\dd x}{2+8nx}
 =\frac{\log(1+n/4)}{8n}.
\end{equation}

This calculation explains the logarithm. Times below $1/n$
alone contribute a quantity of order at most $1/n$. Above
$1/n$ the lower bound is comparable to $1/(nx)$, so each
dyadic interval of times up to a fixed positive constant
contributes a comparable amount. The shrinkage of the arcs
costs a bounded factor because $n\epsilon$ is bounded.

The overlap in Figure~\ref{fig:arcs} is precisely the coefficient of
the quadratic term in \eqref{eq:parent}.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[paper]
\foreach \u/\ang/\e/\lab/\mass in {0/18/1.8/{x=1/20$\\$e=1/200}/{\mu_F\ge\log(1+n/4)/(8n)},7.4/108/0/{x=3/10$\\$e=0}/{\mu_E\le1/(2(n+4))}}{
\begin{scope}[xshift=\u cm]
\draw[ink!25] (0,0) circle(1.4);
\draw[valid,line width=2pt] (\e:1.4) arc[start angle=\e,end angle={180-\e},radius=1.4];
\draw[ink,line width=2pt] ({180+\ang+\e}:1.6) arc[start angle={180+\ang+\e},end angle={360+\ang-\e},radius=1.6];
\draw[fail,line width=3pt] (\e:1.18) arc[start angle=\e,end angle={\ang-\e},radius=1.18];
\node[right] at (1.72,0) {$0$};
\node[left] at (-1.72,0) {$1/2$};
\node at (0,0) [align=center] {$\lab$};
\node at (0,-2.05) {$\mass$};
\end{scope}}
\end{tikzpicture}
\caption{The phase increases counterclockwise around the circle of phases.
The middle arc is $I_0^e$, the outer arc is $x+I_1^e$, and the inner
arc marks their intersection. Its normalized length is
$(x-2e)_+$ for $0<x<1/2$. The early example uses $n=2$.
The bounds below the circles integrate over the full windows
$J_F$ and $J_E$, respectively.}
\label{fig:arcs}
\end{figure}

\subsection{Realization of the product measure}
For $R>0$ let $Q_R=(-R,R)^{D-1}$. Write $\Phi_x(y)$ for
$(\phi_v(x,y))_{v\in\mathcal V}$. We use the following elementary
form of equidistribution.

\begin{lem}\label{lem:equi}
At each fixed $x$ the pushforwards of normalized Lebesgue
measure on $Q_R$ under $\Phi_x$ converge weakly to product
Haar measure as $R\to\infty$. In particular the probabilities
of $\mathcal A_e(x)$ converge.
\end{lem}
\begin{proof}
Let $k$ be an integer vector and put
$\zeta=\sum_v k_v\xi_v$, $\alpha=\sum_v k_va_v$. Then
\begin{equation}
\begin{aligned}
 &\frac1{|Q_R|}\int_{Q_R}
 \exp(2\pi i\, k\cdot\Phi_x(y))\dd y\\
 &\hspace{1cm}=\exp(2\pi i\alpha x)
 \prod_{j=1}^{D-1}\frac{\sin(2\pi R\zeta_j)}{2\pi R\zeta_j},
\end{aligned}
\end{equation}
with every zero-frequency factor equal to one. For $k=0$
this equals one. Otherwise \eqref{eq:nonres} guarantees at
least one factor tending to zero, while the others have modulus
at most one. Linearity gives convergence for trigonometric
polynomials. Uniform approximation gives convergence for all
continuous functions of the phase tuple. Finally a neighborhood
of the finite collection of arc endpoints defining the boundary
can be given arbitrarily small Haar measure. Sandwich the
indicator by continuous minorants and majorants whose integrals
differ by at most this neighborhood measure. This proves the
last assertion.
\end{proof}

The use of a large box is indispensable to this proof. For each
fixed finite depth the torus has finite dimension. All estimates
on the limiting probabilities are uniform, whereas the rate of
convergence in the lemma may deteriorate with depth and with
near relations between the phase vectors. We only choose $R$
after fixing those vectors.

\par\smallskip\noindent\textit{Finite accuracy and the order of the limits.}
We spell out how much uniformity the realization argument
actually needs. For $e=0$ or $\epsilon$, let
$\Gamma_v(x,e)$ be the four endpoints of the two translated
arcs at $v$. The union of the sets
\begin{equation}
 \{U:\dist_{\T}(U_v,\Gamma_v(x,e))\le\tau\}
\end{equation}
over the internal vertices has Haar measure at most
$8\tau|\mathcal V|$. This estimate is uniform in the position of
all endpoints. Outside this set the truth values of all tests
are unchanged by perturbing every coordinate by less than $\tau$.
Consequently upper and lower continuous approximations may be
chosen, for example by using the distance to the survival set
and to its complement in the maximum metric. Their discrepancy
in Haar integral is at most $8\tau|\mathcal V|$.

For fixed $x$, after choosing such a margin and approximating
by a trigonometric polynomial, the remaining error is controlled
by finitely many quantities of the form
\begin{equation}
 \min\left(1,\frac{1}{2\pi R\|\sum_v k_v\xi_v\|_\infty}\right).
\end{equation}
This follows from the product formula in Lemma~\ref{lem:equi}
by retaining only the coordinate of maximal absolute frequency.
There need not be a common lower bound on the denominator
over all nonzero integer vectors. Only finitely many occur
in any one polynomial. In the actual choice of $R$ below,
dominated convergence in $x$ avoids choosing a polynomial
simultaneously for uncountably many $x$.

There are therefore two distinct margins. The number
$\epsilon$ is a geometric tolerance that remains fixed while
the box expands. The auxiliary approximation margin $\tau$ tends
to zero in the proof of convergence at that fixed tolerance.
Neither margin is related to the radius of a cylinder, which
will be chosen only after the compact subset has been selected.

\subsection{A single box for both events}
Set $C_0=1+\max_s\|w_s\|_\infty$ and form the bounded open sets
\begin{equation}
\begin{aligned}
 E_R&=\{(x,y)\in J_E\times Q_{R+C_0}:
                     \Phi_x(y)\in\mathcal A_0(x)\},\\
 F_R&=\{(x,y)\in J_F\times Q_R:
                     \Phi_x(y)\in\mathcal A_\epsilon(x)\}.
\end{aligned}
\end{equation}
Openness follows by writing both tests as finite unions and
intersections of inverse images of open arcs. The normalized
cross-sectional measures are measurable functions of $x$
bounded by one. By Lemma~\ref{lem:equi} and dominated convergence,
\begin{equation}
 \frac{|E_R|}{|Q_{R+C_0}|}\longrightarrow\mu_E,\qquad
 \frac{|F_R|}{|Q_R|}\longrightarrow\mu_F .
\end{equation}
The factor $(1+C_0/R)^{D-1}$ tends to one for fixed $D$.
Choose a finite $R$ so the first normalized measure lies in
$[\mu_E/2,2\mu_E]$, the second is at least $\mu_F/2$, and the
box factor is at most two. For $E=E_R$, $F=F_R$ this gives
\begin{equation}
 \frac{|F|}{|E|}\ge\frac{\mu_F}{8\mu_E}
 \ge\frac{n+4}{32n}\log(1+n/4)
 \ge\frac1{128}\log(n+1).
\end{equation}
The last inequality uses concavity of $\log$ at the convex
combination of $1$ and $1+n$. This proves \eqref{eq:output}
with an absolute constant. No probability remains in the
description of $E$ and $F$.

\subsection{Keeping a complete path during motion}
For $(x,y)\in F$ choose one surviving word $s$. For
$x'\in J=[9/32,11/32]$ set $y'=y+(x'-x)w_s$. If $v$ is an
ancestor of $s$ and $\iota$ the next digit, then on the circle
\begin{equation}
\begin{aligned}
 &(\phi_v(x',y')-\iota x')-(\phi_v(x,y)-\iota x)\\
 &\qquad=(x'-x)(a_v+\xi_v\cdot w_s-\iota)\pmod1.
\end{aligned}
\end{equation}
The right side has a representative of modulus less than~$\epsilon$,
uniformly in $x'\in J$, by~\eqref{eq:speed}.
The initial point of the arc test belongs to $I_\iota^\epsilon$,
so the final point belongs to $I_\iota^0$ even at either endpoint
of $J$. This uses a pointwise margin at each vertex. There is
no sum of $n$ displacement errors in this step.

We have $\|y'-y\|_\infty<C_0$ and $J\subset J_E$. Thus the
whole closed segment parametrized by $J$ is inside $E$. Its
midpoint has first coordinate $10/32$ and its half-length in
that coordinate is $1/32$. Every $x\in J_F$ has distance less
than $10/32$ to that midpoint. The twelvefold extension has
half-length $12/32$ in that coordinate, leaving a strict margin.
The chosen point of $F$ is on the actual supporting line.
We never need a measurable choice of the word $s$ across $F$.

Figure~\ref{fig:segment} records the margin on the supporting
line before we thicken the segment.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper,x=.55cm]
\fill[ink!7] (0,0) rectangle (2,2.15);
\fill[valid!10] (8,0) rectangle (12,2.15);
\draw[->,thin] (-2.6,0)--(23,0) node[right] {$32x$};
\foreach \t in {-2,0,2,8,9,10,11,12,22}
\draw (\t,0)--++(0,-.08) node[below] {$\t$};
\draw[ink!70,densely dashed,thick] (-2,.46)--(22,1.9);
\draw[valid,line width=3pt] (9,1.12)--(11,1.24);
\foreach \t in {-2,9,10,11,22}
\draw[ink!45,dotted] (\t,0)--(\t,{.58+.06*\t});
\fill[ink] (1,.64) circle (2pt) node[above right] {point of $F$};
\fill[valid] (10,1.18) circle (2pt);
\node[above] at (1,2.15) {$J_F$};
\node[above] at (10,2.15) {$J_E$};
\draw[valid,<-] (10,1.32)--(12.8,2.2) node[right] {segment in $E$};
\draw[<->,ink!80] (-2,-.8)--node[fill=white] {twelvefold extension} (22,-.8);
\end{tikzpicture}
\caption{The horizontal scale is exact. The shaded strips specify
only the time windows. The segment spans $[9,11]$ in the coordinate
$32x$, so its extension about $10$ spans $[-2,22]$ and covers
the entire early window along the chosen line.}
\label{fig:segment}
\end{figure}

\subsection{Returning to the original metric}
Here is the precise compactness argument used to turn segment
relations into finite circular tubes. It is convenient in other
coordinate systems as well.

\begin{lem}[Thickening after transport]\label{lem:thick}
Suppose $E,F$ are bounded nonempty open sets. For every $q\in F$
suppose there is a closed segment $I_q\subset E$ whose
concentric extension by $A$ contains $q$ in its relative interior.
Suppose the displacement vectors of the segments belong to a
finite set of nonzero vectors. For an invertible linear map $U$,
a radius cap $\delta>0$ and any $0<\gamma<1$ there are finitely
many circular cylinders with axes parallel to the transformed
displacements, lengths at least one and radii at most $\delta$,
such that
\begin{equation}
 |\bigcup AP|/|\bigcup P|\ge(1-\gamma)|F|/|E|.
\end{equation}
\end{lem}
\begin{proof}
Let $l_*>0$ be the minimum norm of the transformed displacements.
Choose $b=\max(1,l_*^{-1})$. The segments $bU I_q$ have length
at least one. Multiplication by $b^D|\det U|$ affects each of
the two volumes identically. By inner regularity take a compact
$K\subset bUF$ with $|K|\ge(1-\gamma)|bUF|$.

For $z=bUq$ in $K$ the segment $bUI_q$ has positive distance
$d_z$ to the complement of $bUE$, by compactness and openness.
Choose a cylindrical tube about this segment with radius
$\min(d_z/2,\delta,1)/2$. The tube is inside $bUE$ and the
radius is at most its length. The point $z$ has zero transverse
distance from its axis and lies strictly between the extended
end planes. The interiors of the extended tubes therefore cover
$K$. Select a finite subcover. Its unextended union has measure
at most $|bUE|$ and the extended union has measure at least
$|K|$. Division proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:real}]
Use Lemma~\ref{lem:thick} with $U=T^{-1}$, $\gamma=1/2$ and
$A=12$. The displacement vectors are exactly $(1,w_s)/16$
for the chosen words. In the original space they become
$\omega_s/(16h(\omega_s))$, so the axes are allowed irrespective
of the signs of the denominators. The choice of radii takes
place in the original metric. In particular no bound on an
eccentricity introduced by $T$ is needed. The preceding volume
estimate gives $c=1/256$ and the radii may obey any prescribed
positive upper bound. This proves both parts of the theorem.
\end{proof}

\subsection{The two indicator tests}
\begin{cor}\label{cor:bad}
Infinite rank implies \eqref{eq:kak} with finite families.
Such finite witnesses rule out restricted weak type for both
operators at every finite $p\ge1$. For countably many axes the
same obstruction applies to any measurable unions in
\eqref{eq:kak}.
\end{cor}
\begin{proof}
Choose $\delta=2^{-n}$ in Theorem~\ref{th:real}. More generally,
let $P$ have center $z$, length $L$, radius $r$ and unit direction
$\omega$. If $x=z+t\omega+v\in AP$, with $v\perp\omega$,
then $|t|\le AL/2$ and $|v|\le r$. The interval of parameters
$s$ with $|t+s|\le L/2$ has length $L$ and lies in
$[-(A+1)L/2,(A+1)L/2]$. Along it $x+s\omega$ belongs to $P$.
Thus for the original union $E$ and extended union $F$,
\begin{equation}
 D_\Om\one_E\ge 1/(A+1),\qquad M_\Om\one_E\ge 1/A
 \quad\text{on }F.
\end{equation}
The second estimate uses $AP$ itself, whose volume is $A|P|$.
For countably many axes take a common exceptional null set
outside which the restrictions of the measurable indicator to
the corresponding lines are locally integrable. For each fixed
axis such a null set exists by Fubini. The interval containment
applies on every remaining line, independently of the number of
tubes. Taking $\alpha=1/(A+2)<1/(A+1)$ in either estimate forces
a restricted weak constant at least
$(|F|/|E|)^{1/p}/(A+2)$. In particular $A=12$ gives $\alpha=1/14$.
For a countable family of axes
monotone convergence of the level sets identifies this constant
with the supremum over finite subfamilies.
\end{proof}

\subsection{Dependence on the extension factor}
The fixed factor 12 can be exchanged for any prescribed $A>1$
at the expense of a quantitative loss. This also checks that
the construction does not exploit a changing family of large
extension factors. Let $q=\ceil{\log 12/\log A}$ and, for the
tubes at stage $n$, write
\begin{equation}
 U_j=\bigcup_P A^jP,\qquad 0\le j\le q .
\end{equation}
Extension changes the length about the same center, so
$A(A^{j-1}P)=A^jP$ and $12P\subset A^qP$. Thus
\begin{equation}
 \prod_{j=1}^{q}\frac{|U_j|}{|U_{j-1}|}
 =\frac{|U_q|}{|U_0|}
 \ge\frac{\log(n+1)}{256}.
\end{equation}
At least one of the factors is at least the $q$th root of
the last expression. Choose such a $j$ and use the tubes
$A^{j-1}P$ as the new original family. Their lengths are still
at least one and their radii have not changed. The new gain
tends to infinity since $q$ is independent of $n$. This argument
uses finitely many concentric extensions and only the nesting
of the intervals on each axis.

One can also impose an arbitrary diverging sequence of length
lower bounds, by choosing the common dilation in
Lemma~\ref{lem:thick} before choosing the radii. Prescribing the
same length for different axes would be a different restriction.
The proof allows the lengths to depend on $h(\omega_s)$ as
permitted in the original definition.

\subsection{Uniform radii at a fixed stage}
In the open-set construction the radius may even be made common
within each finite stage. The minimum of the radii in a selected
finite subcover alone need not work, because shrinking the
extended tubes can lose coverage. We give the additional
compactness argument.

Use the compact output $K$ from Lemma~\ref{lem:thick} and keep
the finite collection of displacement vectors $d$ after dilation.
For each $z\in K$, a segment has midpoint $z+\lambda d$,
where $|\lambda|<A/2$. In our construction the midpoint
displacement as a fraction of the full segment length is at
most five, so $|\lambda|\le5$ and $A/2=6$.
With $E'$ the open input after transport, consider
\begin{equation}
 m(z)=\max_d\,\max_{|\lambda|\le5}
 \min_{|u|\le1/2}\dist(z+(\lambda+u)d,(E')^c).
\end{equation}
The inner distance is $1$-Lipschitz in $z$, and taking minima
or maxima over fixed compact sets preserves this bound. Every
$z\in K$ has $m(z)>0$ by the witnessing segment. Hence
$\min_K m>0$. Choose a single radius strictly smaller than
this minimum, the desired cap and one. At each point choose
maximizing $d,\lambda$. The resulting tube is contained in
$E'$ and its extension contains $z$ in its interior. A finite
subcover now works with the common radius already fixed.
This strengthening uses the strict uniform longitudinal margin
of the present construction.

\subsection{Testing with smooth functions}
The finite tube obstruction also gives norm lower bounds on
$C_c^\infty$. Use closed cylinders and let $U$ be their
unextended union. It is compact and its $\rho$-neighborhood
has measure tending to $|U|$. Choose $\rho$ so the latter
measure is at most $(1+\gamma)|U|$. Convolve the indicator of
the $\rho/2$-neighborhood with a nonnegative smooth kernel
of integral one supported in the ball of radius $\rho/4$.
The resulting $f$ equals one on $U$, lies between zero and
one and has support in the $\rho$-neighborhood. Thus
$\|f\|_p^p\le(1+\gamma)|U|$. The two lower tests on the
extended union survive pointwise. Letting $\gamma$ decrease
shows that the ratio obstruction is present on smooth inputs
as well. For restricted weak type the indicator itself is used,
so the conclusion there makes no approximation assumption.

See Appendix~\ref{sec:lift} for a direct choice of phases for the example.

\section{Boundedness under finite adaptive complexity}\label{sec:upper}

\subsection{The analytic input}
We use the following specialization of \citet[Theorem A]{PR}. For a finite set $S$ in an open orthant in
orthonormal coordinates on $\R^m$, $m\ge2$, and $1<p<\infty$,
\begin{equation}\label{eq:PR}
 \|D_S\|_{p\to p}\le C_{m,p}
 \sup_{i<j,\ l\in\Z}\|D_{S_{ij,l}}\|_{p\to p}.
\end{equation}
The coordinates in this display are the coordinate functionals.
The sequence of positive thresholds is $2^{-l}$ for every pair,
with adjacent ratio $1/2$. The coordinate-zero term in that theorem
is empty. A reflection treats any orthant. The directional line
operator in \citet{PR} is denoted there by $M_S$.

\subsection{Proof strategy for the dyadic localization estimate}
We include a proof of \eqref{eq:PR} following the localization
and square-function argument of \citet[Section 1]{PR}. This also
specifies which features of the slices enter the bound. We
use the classical Marcinkiewicz multiplier theorem in its
product derivative form and the scalar Khintchine inequalities.
The interpolation needed below will be written as an elementary
factorization of a sequence of functions.

Reflect coordinates so that $\omega_j>0$ for all $j$. Write
$\Sigma=\{(j,k):1\le j<k\le m\}$. A direction determines one
integer $l_{jk}$ for each pair by
\begin{equation}
 2^{l_{jk}}<\omega_k/\omega_j\le2^{l_{jk}+1}.
\end{equation}
Use $\lambda=(l_{jk})_{(j,k)\in\Sigma}$ for this list of indices,
and let $S_\lambda$ be the directions in $S$ producing this list.
For now $S$ is finite and nonempty, so the set $\Lambda$ of
nonempty cells is finite. Put
\begin{equation}
 A=\|D_S\|_{p\to p},\qquad
 B=\sup_{j<k,l}\|D_{S_{jk,l}}\|_{p\to p}.
\end{equation}
The single-axis inequality ensures $A<\infty$, possibly with a
bound depending on cardinality. Also $1\le B\le A$, by taking a
nonempty slice and testing a continuous compactly supported function
at very small scales. Our goal is $A\le C_{m,p}B$ independently
of the number of cells.

A frequency nearly perpendicular to $\omega$ at large coordinate
scale has at least two comparable contributions with opposite
signs in the sum $\omega\cdot\xi$. One of the pair indices
in $\lambda$ detects that cancellation. We first separate off
the low coordinate scales. For the remaining frequencies we
use inclusion and exclusion over the possible detecting pairs.
Products involving several pairs can share variables. The square
function estimate below handles them without an independence
assumption on those variables.

\subsection{Smooth majorants of line averages}
Take the Fourier transform with kernel $\exp(-2\pi i x\cdot\xi)$.
Choose a nonnegative even Schwartz function $\psi$ on the line
with $\psi\ge1$ on $[-1,1]$ and $\supp\widehat\psi\subset[-1,1]$.
For instance start with a smooth compactly supported even real
bump of positive integral, square its inverse Fourier transform,
dilate to make it positive on $[-1,1]$ and normalize its minimum
there. An additional dilation can ensure the support condition.
Define
\begin{equation}
 P_{\omega,t}f(x)=\int_\R f(x-s\omega)t^{-1}\psi(s/t)\dd s .
\end{equation}
For $f\ge0$ its supremum dominates the centered averages. Conversely
for any complex $g$ we have
\begin{equation}
 |P_{\omega,t}g|\le C D_{\{\omega\}}g .
\end{equation}
Indeed the central interval costs at most $2\|\psi\|_\infty$
times the maximal function. On $2^jt<|s|\le 2^{j+1}t$,
$j\ge0$, the decay of order three gives a bound
$C2^{-3j}t^{-1}$ on the kernel, and the integral of $|g|$
there is at most $2^{j+2}tD_{\{\omega\}}g$. The sum converges.
The multiplier of $P_{\omega,t}$ is
$\widehat\psi(t\omega\cdot\xi)$, supported where
$|t\omega\cdot\xi|\le1$.

Choose $\chi\in C_c^\infty(\R)$ equal to one on $[-2,2]$ and
supported in $[-4,4]$. Put
\begin{equation}
 \widehat{L_{\omega,t}f}(\xi)=
 \left(\prod_{j=1}^m\chi(t\omega_j\xi_j)\right)
 \widehat\psi(t\omega\cdot\xi)\widehat f(\xi).
\end{equation}
With $\zeta_j=t\omega_j\xi_j$ this multiplier is a fixed smooth
compactly supported function of $\zeta$. Its inverse transform
$K$ in the $\zeta$ variables satisfies
$|K(z)|\le C_m\prod_j(1+|z_j|)^{-2}$. Thus the physical kernel
is bounded by
\begin{equation}
 C_m\prod_{j=1}^m
 \frac1{t\omega_j}\left(1+\frac{|x_j|}{t\omega_j}\right)^{-2}.
\end{equation}
Let $\mathcal S$ be the composition of the $m$ coordinate
Hardy--Littlewood maximal operators, in one fixed order. Integrate
the majorant one variable at a time and sum dyadic intervals as
above. We obtain the pointwise estimate
\begin{equation}\label{eq:low}
 \sup_{\omega,t}|L_{\omega,t}g|\le C_m\mathcal S g,
 \qquad \|\mathcal S g\|_p\le C_{m,p}\|g\|_p.
\end{equation}
No positive lower bound on the coordinates of $\omega$ was used.

\subsection{Detecting cancellation by a pair}
Put $H_{\omega,t}=P_{\omega,t}-L_{\omega,t}$. On the nonzero
set of its multiplier, the numbers $z_j=t\omega_j\xi_j$ satisfy
\begin{equation}\label{eq:cancel}
 \left|\sum_j z_j\right|\le1,\qquad M:=\max_j|z_j|>2 .
\end{equation}
Choose an index attaining $M$. The sum of the moduli of terms
with the opposite sign is at least $M-1>M/2$. Some opposite
term therefore has modulus greater than $M/(2m)$. After ordering
these two indices as $j<k$ we have
\begin{equation}
 \frac1{2m}\le -\frac{z_j}{z_k}\le 2m,\qquad
 \frac1{2m}\le 2^{-l_{jk}}\frac{-\xi_j}{\xi_k}\le4m.
\end{equation}
Choose $0\le\theta\le1$ smooth of compact support in
$(1/(4m),8m)$, identically one on $[1/(2m),4m]$. For
$\sigma=(j,k)$ write
\begin{equation}
 \kappa_{\sigma,l}(\xi)=
 \theta\left(2^{-l}\frac{-\xi_j}{\xi_k}\right)
\end{equation}
off the coordinate planes, assigning zero where this expression
is undefined. The corresponding operator is $K_{\sigma,l}$.
All multiplier identities below are almost everywhere in
frequency space. In particular we need no smoothness at a
simultaneous zero of two coordinates.

For $\omega\in S_\lambda$, at least one factor
$1-\kappa_{\sigma,l_\sigma}$ vanishes on the nonzero set in
\eqref{eq:cancel}. Hence
\begin{equation}
 H_{\omega,t}\prod_{\sigma\in\Sigma}
 (I-K_{\sigma,l_\sigma})=0.
\end{equation}
Expanding the product gives
\begin{equation}\label{eq:incex}
 H_{\omega,t}f=
 \sum_{\varnothing\ne\Gamma\subset\Sigma}
 (-1)^{|\Gamma|+1}H_{\omega,t}K_{\Gamma,\lambda|_\Gamma}f,
\end{equation}
where $K_{\Gamma,\mu}=\prod_{\sigma\in\Gamma} K_{\sigma,\mu_\sigma}$.
The number of terms is $2^{m(m-1)/2}-1$. This cost is entirely
dimensional. For each fixed subset $\Gamma$ the product only
depends on the retained indices $\mu=\lambda|_\Gamma$.

\subsection{The square function for a set of pairs}
\begin{lem}\label{lem:square}
For any nonempty $\Gamma\subset\Sigma$ and any finite
$J\subset\Z^\Gamma$,
\begin{equation}
 \norm{\left(\sum_{\mu\in J}|K_{\Gamma,\mu}f|^2\right)^{1/2}}_p
 \le C_{m,p}\|f\|_p,\qquad 1<p<\infty .
\end{equation}
\end{lem}
\begin{proof}
The product form of the Marcinkiewicz theorem used here says that
a bounded symbol $a$, smooth on open orthants, is an $L^p$
multiplier with norm at most $C_{m,p}C$ if for every
$\alpha\in\{0,1\}^m$,
\begin{equation}
 \sup_{\xi_1\cdots\xi_m\ne0}
 \left|\left(\prod_j\xi_j^{\alpha_j}\right)
       \partial^\alpha a(\xi)\right|\le C .
\end{equation}
Indeed these bounds imply the dyadic rectangular variation
conditions by integrating each differentiated variable against
$\dd \xi_j/|\xi_j|$ on an interval of ratio two. This is the
multiplier input in \citet[Lemma 1.2]{PR}.

For signs $\epsilon_\mu\in\{-1,1\}$ consider
\begin{equation}
 a(\xi)=\sum_{\mu\in J}\epsilon_\mu
            \prod_{\sigma\in\Gamma}\kappa_{\sigma,\mu_\sigma}(\xi).
\end{equation}
For fixed nonzero coordinates the support of a single factor
requires the quotient to have the correct sign and requires
\begin{equation}
 \frac{1}{4m}<2^{-l}|\xi_j/\xi_k|<8m .
\end{equation}
There are at most $2+\ceil{\log_2(32m^2)}$ choices of $l$,
even if the factor is replaced by a derivative. Off the
coordinate planes, applying $\xi_j\partial_j$ or
$\xi_k\partial_k$ to a function of
$z=-2^{-l}\xi_j/\xi_k$ acts respectively as
$z\,d/dz$ or $-z\,d/dz$. All derivatives of this kind of order
at most $m$ are bounded uniformly on the support. The others
vanish. For a mixed derivative with distinct variables the
weighted derivative equals the product of these coordinate
differentiations. Distributing them by the product rule gives
at most $|\Gamma|^m$ terms for each $\mu$. The count of possible
$\mu$ is bounded by the product of the individual counts, even
when several factors involve a common coordinate. This verifies
the derivative bounds independently of the signs and of $J$.

Finally choose the signs independently with equal probabilities.
Scalar Khintchine at each point and Tonelli give
\begin{equation}
 \int\left(\sum_\mu|K_{\Gamma,\mu} f|^2\right)^{p/2}
 \lesssim_p
 \mathbb E\norm{\sum_\mu\epsilon_\mu K_{\Gamma,\mu} f}_p^p
 \lesssim_{m,p}\|f\|_p^p .
\end{equation}
This proves the lemma.
\end{proof}

\subsection{Grouping by the retained indices}
For a fixed nonempty $\Gamma$, let $J$ be the projection of
$\Lambda$ onto these indices and define
\begin{equation}
 S^\Gamma_\mu=\bigcup_{\lambda|_\Gamma=\mu}S_\lambda,\qquad
 f_\mu=K_{\Gamma,\mu}f .
\end{equation}
Each such union lies in $S_{\sigma,\mu_\sigma}$ for every
$\sigma\in\Gamma$. Thus its line operator has norm at most $B$.
This is the point where nonemptiness of $\Gamma$ matters.
Counting all completions of $\mu$ separately could introduce
a factor depending on the number of directions.

Let $T_\mu=D_{S^\Gamma_\mu}+\mathcal S$ on nonnegative inputs,
using absolute values on general inputs. For a sequence $g$
write $T^*g=\sup_\mu T_\mu g_\mu$. The bounds for $P$ and $L$
and \eqref{eq:incex} give, for nonnegative Schwartz $f$,
\begin{equation}\label{eq:major}
 D_S f\le C_m\left(\mathcal S f+
 \sum_{\varnothing\ne\Gamma\subset\Sigma}
 T^*((K_{\Gamma,\mu}f)_{\mu\in J})\right),
\end{equation}
where the sequence operator is formed anew for each $\Gamma$.
To justify the pointwise step, one may first take positive
rational scales. The fixed-scale identities hold in $L^2$ by
the multiplier formulas, hence off a common null set for the
finitely many directions and countably many scales. The bound
on the original line averages then extends to every radius by
continuity of the integral of a locally integrable restriction.

We need the following two sequence estimates:
\begin{align}
 \|T^*g\|_p&\le C_{m,p} B
 \norm{\left(\sum_\mu |g_\mu|^p\right)^{1/p}}_p,
 \label{eq:seqp}\\
 \|T^*g\|_p&\le C_{m,p} A\norm{\sup_\mu |g_\mu|}_p .
 \label{eq:seqinf}
\end{align}
For the first, dominate the $p$th power of a supremum by the
sum and use $\|T_\mu\|_{p\to p}\le B+C_{m,p}$. For the second,
dominate pointwise by $(D_S+\mathcal S)(\sup_\mu|g_\mu|)$.
The additive constants can be absorbed because $A,B\ge1$.

\subsection{Two exponent ranges}
If $p\ge2$, then $\ell^2$ dominates $\ell^p$ pointwise.
Apply \eqref{eq:seqp} and Lemma~\ref{lem:square} in
\eqref{eq:major}. Taking norms gives $A\le C_{m,p}B$.

For $1<p<2$, put $\theta_0=p/2$. We give a direct proof of the
intermediate sequence estimate to avoid assumptions about the
linearization of the maximal operator. Let
\begin{equation}
 G=\left(\sum_\mu |g_\mu|^2\right)^{1/2},\qquad
 V_\mu=G(|g_\mu|/G)^{2/p}
\end{equation}
on $\{G>0\}$ and zero elsewhere. Then
\begin{equation}
 |g_\mu|=V_\mu^{\theta_0}G^{1-\theta_0},\qquad
 \sum_\mu V_\mu^p=G^p.
\end{equation}
Every positive average satisfies the corresponding multiplicative
inequality by H\"older's inequality. Suprema preserve it, as do
compositions of positive monotone operators with that property.
For a sum of two such operators use H\"older on the two summands.
In particular
\begin{equation}
 T^*g\le (T^*V)^{\theta_0}
          \big((D_S+\mathcal S)G\big)^{1-\theta_0}.
\end{equation}
H\"older in the spatial variable, followed by \eqref{eq:seqp}
and the argument of \eqref{eq:seqinf}, gives
\begin{equation}
 \|T^*g\|_p\le C_{m,p} B^{p/2} A^{1-p/2}\|G\|_p .
\end{equation}
Apply the square function estimate and \eqref{eq:major}. With
$A,B\ge1$ we obtain
\begin{equation}
 A\le C_{m,p}B^{p/2}A^{1-p/2}.
\end{equation}
Taking the operator norm here is legitimate since for finite
$S$ the a priori bound permits approximation by nonnegative
Schwartz functions in $L^p$. Division by the finite number
$A^{1-p/2}$ and raising to $2/p$ proves \eqref{eq:PR}.
The preliminary cardinality bound has disappeared. The proof
uses the bounded overlap of the frequency regions associated
to geometric scales about zero. It gives no such estimate for
thresholds with an arbitrary positive accumulation point.

\subsection{Changing coordinates at an individual step}
We return to the possibly nonorthogonal coordinate systems
of Definition~\ref{def:cost}. There are two different uses of
Euclidean structure here. In \eqref{eq:PR} we have just used
standard orthonormal coordinates and Euclidean Fourier multipliers.
In applying the resulting line estimate one may first conjugate
the entire family by a linear isomorphism. This is possible
because the supremum includes all segment lengths.

Let $V$ have dimension $m$, with its induced Lebesgue measure,
and take $T:V\to\R^m$ invertible. Denote the absolute determinant
in orthonormal coordinates by $J$. For $F=f\circ T^{-1}$ and
$u$ a unit vector in $V$ put $\widetilde u=Tu/|Tu|$. Substitution
of $s=|Tu|\tau$ gives
\begin{equation}
\begin{aligned}
 &\frac{1}{2t}\int_{-t}^t|F(Tx+s\widetilde u)|\dd s\\
 &\qquad=\frac{|Tu|}{2t}
   \int_{-t/|Tu|}^{t/|Tu|}|f(x+\tau u)|\dd\tau .
\end{aligned}
\end{equation}
The last radius ranges over all positive values. Consequently
the two line suprema agree after change of variable. Their
$L^p$ norms scale by the same $J^{1/p}$ as the input norms.
No smallest singular value occurs in the norm ratio.

If all directions lie in $V\subset\R^D$, write
$f_z(y)=f(y+z)$ for $y\in V$ and $z\in V^\perp$. For finite
$S$ the line supremum on the slice is exactly $D_S^V f_z$.
Thus the $p$th power of its ambient norm is
\begin{equation}
 \int_{V^\perp}\|D_S^V f_z\|_{L^p(V)}^p\dd z
 \le C^p\int_{V^\perp}\|f_z\|_{L^p(V)}^p\dd z.
\end{equation}
This verifies that reducing the span has no cost in the
constant. A containing space larger than the span works by
the same identity.

\subsection{Induction through the decomposition}
\begin{lem}\label{lem:upper}
If $S$ has complexity at most $b$, its line maximal operator has
uniform strong bounds for $1<p<\infty$ depending only on $D,p,b$.
\end{lem}
\begin{proof}
First take $S$ finite. A single axis is covered by the
one-dimensional Hardy--Littlewood maximal theorem and Fubini.
Unions cost at most the sum of the bounds. At a basis step work
in the indicated space $V$ by Fubini on its orthogonal complement.
For the isomorphism $T:V\to\R^m$ with components $h_i$, put
$F=f\circ T^{-1}$. Direct change of variables gives
\begin{equation}
 (D_{TS}F)(Tx)=(D_Sf)(x).
\end{equation}
Normalization of $Tu$ changes only the averaging parameter. The
Jacobian cancels in the norm ratio even if $T$ is poorly conditioned.
Remove the coordinate zero sets, which have the previous bound,
and split the rest into at most $2^m$ open orthants. In the new
space use \eqref{eq:PR} with the standard orthonormal basis.
After pulling back, every slice is precisely a subset of a slice
from Definition~\ref{def:cost}. Induction on $b$ now proves the
estimate. The same proof on finite subfamilies is uniform by
heredity. In fact every finite-complexity family is countable
as a set of axes, by induction since the slices and zero sets form
a countable cover. Increasing finite exhaustion and monotone
convergence therefore give the pointwise result.
\end{proof}

For a quantitative version let $L_{D,p}$ dominate one and
the constants in \eqref{eq:PR} for $2\le m\le D$. Let $H_p$
be the one-dimensional centered maximal norm. Then the bound
at complexity $b$ may be taken as
\begin{equation}
 H_p K_{D,p}^b,\qquad K_{D,p}=\max(2,D+2^D L_{D,p}).
\end{equation}
Indeed two pieces require a factor two. At a basis node there
are at most $D$ coordinate-zero pieces and at most $2^D$
orthants. All the infinitely many scale choices enter by a
supremum in \eqref{eq:PR}. At a zero set the dimension may
drop, but its complexity has already dropped by one by the
definition of a legal decomposition. Applying the bound with
$b=C_D$ from Remark~\ref{sec:costrec} verifies the dependence
on $D,p,\eta,R$ promised in Theorem~\ref{th:analytic}.

\subsection{An orthogonal form of the decomposition}
Theorem~\ref{th:analytic} does not require this geometric alternative to conjugating line averages.
It clarifies the distinction between selecting coordinates for
all pairs and merely translating a collection of pair ratios.
Define orthogonal complexity by the same rules as in
Definition~\ref{def:cost}, requiring every basis of forms in
a slicing step to be orthonormal in its Euclidean dual space.

\begin{prop}\label{prop:orth}
For fixed $D$ any set of complexity at most $b$ has orthogonal
complexity bounded in terms of $D,b$ alone.
\end{prop}
\begin{proof}
Induct on $b$. The assertion for a single axis and the union
step are immediate from the identical rules. At a basis step
with forms $h_1,\ldots,h_m$ the old slices and zero sets have
uniformly bounded orthogonal complexity by induction. Remove
the zero sets first. A fixed Gram--Schmidt order need not
control a ratio pointwise. We allow one of finitely many orders,
chosen according to the point.

\par\smallskip\noindent\textit{Pivoting.}
At $u\in S$ suppose several forms have been selected. For each
unselected $h_j$ let $v_j$ be its orthogonal projection onto
the complement of their span. All these projections are nonzero
by independence. Select a form minimizing $|h_j(u)|/\|v_j\|$.
Fix a rule for ties. There are at most $m!$ possible permutations.
Restrict to the part producing one permutation, renumber in
that order and perform unnormalized Gram--Schmidt:
\begin{equation}
 u_j^*=h_j-\sum_{l<j}p_{jl}u_l^*,\qquad
 p_{jl}=\frac{\langle h_j,u_l^*\rangle}{\|u_l^*\|^2}.
\end{equation}
These are now fixed forms on the whole part. The renumbering
can reverse old ratios, at a cost of at most two adjacent slices.

For $l<j$, at the moment $l$ was selected its projection was
$u_l^*$ and that of $h_j$ was a vector $v_j$ with
$\|v_j\|\ge|\langle h_j,u_l^*\rangle|/\|u_l^*\|$.
Minimality gives
\begin{equation}
 |p_{jl}h_l(u)|\le
 \frac{\|v_j\|}{\|u_l^*\|}|h_l(u)|\le |h_j(u)|.
\end{equation}
It follows successively that
\begin{equation}
\begin{aligned}
 |u_j^*(u)|&\le |h_j(u)|+
       \sum_{l<j}2^{l-1}|p_{jl}h_l(u)|\\
 &\le 2^{j-1}|h_j(u)|.
\end{aligned}
\end{equation}
This prevents an earlier form with a large coefficient from
dominating a later evaluation by an uncontrolled amount.

\par\smallskip\noindent\textit{Cancellation.}
Expand the same form in the original basis:
$u_j^*=h_j+\sum_{l<j}a_{jl}h_l$. At a point where
$|u_j^*(u)|<|h_j(u)|/2$, let $M$ be the largest absolute
summand in the expansion, including $h_j(u)$. The sum of
the remaining moduli is at least $M-|u_j^*(u)|>M/2$.
Thus another summand has modulus at least $M/(2m)$.
For each fixed pair of indices the comparable-summand condition
places their old coordinate ratio in an interval whose outer
to inner radius ratio is $2m$, after multiplication by the
fixed ratio of the coefficients. Only nonzero coefficients
occur in that comparison. It takes at most
$2+\ceil{\log_2(2m)}$ old slices per ordered pair.
The union of all exceptional subsets consequently has uniformly
bounded orthogonal complexity. This removes in particular all
new coordinate zeros.

\par\smallskip\noindent\textit{Returning to orthonormal coordinates.}
On the remaining points, for $e_j=u_j^*/\|u_j^*\|$ we have
\begin{equation}
 2^{-m}\le
 \frac{|e_j(u)/e_i(u)|}{|h_j(u)/h_i(u)|}
 \frac{\|u_j^*\|}{\|u_i^*\|}\le 2^m.
\end{equation}
Hence a dyadic interval for the new ratio requires an interval
of ratio at most $2^{2m+1}$ for the old one. Its position
depends on the lengths of the forms but the number of old
slices is at most $2m+3$. Their intersections with the current
part inherit the old bounds. Apply the orthogonal slice rule,
then reunite the removed sets and the at most $m!$ parts.

For example let $b'$ bound orthogonal complexity at the
preceding step. In each permutation part the exceptional pieces
number at most $m^3(2+\ceil{\log_2(2m)})$ using the expansion
index and ordered pair. The retained part has bound
$b'+\ceil{\log_2(2m+3)}+1$. Combining these by the finite-union
rule and then adding the original zero sets gives a bound
depending only on $D,b'$. This closes the induction.
\end{proof}

The argument allows the basis to change after passing to a new
piece, but at each resulting slicing step it is a single
orthonormal basis for all coordinate pairs. The conjugation
argument gave the shorter norm proof. The orthogonal version
shows directly that ill-conditioned coordinate choices are
dispensable in the geometric decomposition.

\par\smallskip\noindent\textit{An estimate on a single orthant.}
For an illustration of the grouping in \eqref{eq:major}, let
$m=3$ and consider $\Gamma=\{(1,2),(2,3)\}$. A cell has three
indices $l_{12},l_{13},l_{23}$. For one fixed pair of retained
indices $a,b$ the multiplier input is the same function
$g_{a,b}=K_{12,a}K_{23,b}f$ for every completion. Therefore
\begin{equation}
 \sup_{l_{13}}D_{S_{(a,l_{13},b)}}g_{a,b}
 =D_{S_{12,a}\cap S_{23,b}}g_{a,b}.
\end{equation}
Here we abbreviate a pair $(j,k)$ by $jk$. The equality follows
from the union of all nonempty completed cells. The operator on
the right has norm bounded by the smaller of the norms for the
two indicated slices. On the Fourier side, if a term is nonzero,
both $2^{-a}|\xi_1/\xi_2|$ and $2^{-b}|\xi_2/\xi_3|$ lie in
the fixed support interval. There are boundedly many choices for
each index at this frequency. Differentiation in $\xi_2$ acts
on both factors with opposite logarithmic signs and produces
two bounded terms. This is the first case in which a tensor
argument based on disjoint coordinate variables would fail.
The full product derivative bound in Lemma~\ref{lem:square}
accounts for this sharing explicitly.

\subsection{Line restrictions and the full supremum}
For a countable set of directions and $f\in L^p(\R^D)$,
Fubini applied on bounded boxes in coordinates parallel to
each direction gives a common set of full measure on which all
the restrictions are locally integrable. Two representatives
of $f$ give identical line integrals there, after another
countable intersection. For each such point and direction the
integral over a centered segment is continuous in its positive
length. Consequently the supremum is a measurable supremum over
a countable set of directions and rational radii. Finite
exhaustion gives exactly this operator almost everywhere.

The same conclusion about measurability for tube averages is
even simpler. For $f$ locally integrable and a fixed tube, a
slight concentric enlargement in all coordinates makes an
included point interior and changes the average continuously
by absolute continuity of the integral. Thus strict superlevel
sets are open unions of interiors of tubes with average above
the level. This observation is independent of the cardinality
of the direction set.

\subsection{Circular cylinders}
\begin{lem}[Line to cylinder]\label{lem:cyl}
For any finite or countable family of axes one has
$M_\Om f\le c_D D_\Om(\mathcal M f)$ almost everywhere for
$f\in L^p$, $1<p<\infty$, where $\mathcal M$ denotes the centered
ball maximal operator.
\end{lem}
\begin{proof}
Let $\mathcal M$ denote the centered ball maximal operator. For
$x\in P$, where $P$ has axis $\omega$, length $L$ and radius $r\le L$,
\begin{equation}\label{eq:ball}
 \frac1{|P|}\int_P |f|\le
 \frac{c_D}{4L}\int_{-2L}^{2L}\mathcal M f(x+s\omega)\,ds .
\end{equation}
Indeed for $z\in P$ the displacement $z-x$ has axial component
$t$ with $|t|\le L$ and perpendicular component of length at most
$2r$. For $|s-t|\le r$ the ball of radius $4r$ centered at
$x+s\omega$ contains $z$. This interval lies in $[-2L,2L]$.
Use that ball in the integrand and apply Tonelli. The resulting
weight is bounded below by a dimensional constant times
$r/(Lr^D)$, as required. Hence $M_\Om f\le c_D D_\Om(\mathcal M f)$.

More explicitly, writing $v_j$ for the volume of the unit ball
in $\R^j$, the right side before the dimensional factor is at
least
\begin{equation}
 \frac{2r}{4L\,v_D(4r)^D}\int_P |f|
 =\frac{v_{D-1}}{2\cdot4^D v_D}\frac1{|P|}\int_P |f|.
\end{equation}
This argument is performed in the original Euclidean metric.
In particular it never assumes that a nonorthogonal linear
image of a circular cylinder still has circular section.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:analytic}]
Proposition~\ref{prop:cost} bounds the complexity by $C_D$
from Remark~\ref{sec:costrec}. Use Lemma~\ref{lem:upper}
for $f$ and for $\mathcal M f$, and apply Lemma~\ref{lem:cyl}.
Writing $B_{D,p}$ for the centered ball maximal norm, a bound
for the sum of the two norms is
\begin{equation}
 \left(1+\frac{2\cdot4^D v_D}{v_{D-1}}B_{D,p}\right)
 H_p K_{D,p}^{C_D}\|f\|_p .
\end{equation}
All the indicated constants are finite for $1<p<\infty$.
The countability assertion was proved during the complexity
induction.
\end{proof}

\section{The complete characterization}\label{sec:complete}

\subsection{Closing the four implications}
We first record the dependence of the argument on the quantifiers.
A failure of uniform boundedness is witnessed by a sequence of
finite sets. A failure of \eqref{eq:kak} means there is no
sequence for any one fixed factor $A$. The factor in
Theorem~\ref{th:real} is fixed independently of the finite sets,
and the input radius cap is arbitrary. Thus one can use a
different denominator for each depth when proving the obstruction.
Within each depth the common denominator is indispensable to
the time parametrization in Section~\ref{sec:path}.

\begin{proof}[Proof of Theorem~\ref{th:char}]
We use the item numbers in the statement.

\smallskip\noindent
$(1)\Rightarrow(3)$. Apply Theorem~\ref{th:analytic} at the
given rank, separately for each $1<p<\infty$. The same geometry
serves all exponents.

\smallskip\noindent
$(3)\Rightarrow(2)$. Fix $p=2$ and use either operator.
For a measurable set $E$ of finite measure Chebyshev gives
\begin{equation}
 |\{T\one_E>\alpha\}|
 \le\alpha^{-2}\|T\one_E\|_2^2
 \le\alpha^{-2}\|T\|_{2\to2}^2 |E|.
\end{equation}
The bound restricts to every finite subfamily.

\smallskip\noindent
$(2)\Rightarrow(4)$. First, (2) rules out infinite rank,
since Corollary~\ref{cor:bad} would supply finite families for
which the prescribed operator and the prescribed exponent fail
the estimate. Hence the axes are countable by
Proposition~\ref{prop:cost} and Lemma~\ref{lem:upper}. This
also handles the convention of testing only finite subsets in
(2). Passing to the increasing supremum, the same restricted
weak bound holds for the countable family. The last assertion
of Corollary~\ref{cor:bad} precludes \eqref{eq:kak} for any
fixed $A$, even if the original tube unions use infinitely
many tubes.

\smallskip\noindent
$(4)\Rightarrow(1)$. If $\rk_\eta(\Om)=\infty$, choose for
each $n$ a finite witness at least as deep as $H_n$ in
Theorem~\ref{th:real}. Its conclusion with $\delta=2^{-n}$
gives a sequence of the prohibited kind, with $A=12$ for
the whole sequence. This contradiction finishes the cycle.
The tolerance assertion follows from Lemma~\ref{lem:precision}.
\end{proof}

\subsection{Each operator taken separately}
For either $T=D_\Om$ or $T=M_\Om$ we have shown
\begin{equation}
\begin{aligned}
 \rk(\Om)<\infty
 &\ \Longleftrightarrow\ (\exists p\in[1,\infty))\
       T\text{ has restricted weak type }(p,p)\\
 &\ \Longleftrightarrow\ (\forall p\in(1,\infty))\
       \|T\|_{p\to p}<\infty .
\end{aligned}
\end{equation}
In the middle line the exact meaning is the distribution
inequality in the introduction. In particular no endpoint
interpolation at $p=1$ is required. If there is a strong bound
for the cylinder operator at just one $p>1$, it supplies the
indicator bound directly. Finiteness of the rank follows, and
the line operator is bounded for every $p>1$. Conversely the
ball estimate of Lemma~\ref{lem:cyl} gives the cylinder result
at the same exponent from the line bound.

For an arbitrary collection of sets $S_\alpha$ in fixed
dimension the conclusion has a uniform version. A common
finite depth bound gives common bounds in
Theorem~\ref{th:analytic}. Conversely given a common restricted
weak constant $K$ at exponent $p$, choose $n$ so that
\begin{equation}
 \frac1{14}\left(\frac{\log(n+1)}{256}\right)^{1/p}>K.
\end{equation}
Every member must have depth less than the corresponding
$H_n$. It is enough that each member satisfy this bound for
one of the two operators, with the choice possibly varying
among members.

\subsection{Identifying the full content of a shadow}
Write $r^{\mathrm{sc}}=r^{\mathrm{sc}}_\eta$ for fixed $\eta$. The following
comparison treats both directions uniformly over all coordinate
systems.
\begin{prop}\label{prop:scalar}
For families of bounded real sets, uniformly bounded $r^{\mathrm{sc}}$ is
equivalent to uniform complete-gap covers of finite order.
If $r^{\mathrm{sc}}(U)\le q$, annular order at most $q$ suffices, with bounds
depending only on $q$ and $\eta$.
\end{prop}
\begin{proof}
For the last assertion use induction on $q$. Rank zero allows
at most one point. If $U$ contains at least two distinct points,
apply Corollary~\ref{cor:drop} in dimension two to $(1,u)$ with
$h=1$ on this chart. The selected form has restriction
$g(1,u)=A+Bu$ with $B\ne0$. Indeed the family of spanning full-rank
witnesses is nonempty and a nonzero constant would violate
\eqref{eq:avoid}. Thus each annulus about $-A/B$ is covered by
boundedly many sets of lower rank or by singletons. This proves
the annular bound, followed by Lemma~\ref{lem:ann}.

Conversely apply Lemmas~\ref{lem:ann} and \ref{lem:oneway}.
\end{proof}

\begin{thm}[Fixed observations]\label{th:shadow}
The uniform section cover of Definition~\ref{def:gaps} is
equivalent to $\fixed_\eta(\Om)<\infty$. Moreover
$\fixed_\eta(\Om)=\rk_\eta(\Om)$ in dimension two.
\end{thm}
\begin{proof}
If the fixed rank is bounded, every scalar section coordinate
is a translate of a quotient on a subset, so its depth is bounded
by the same integer. Proposition~\ref{prop:scalar} supplies the
uniform cover.

Conversely take any finite witness for $L/H$. For independent
forms write the quotient using the orthogonal decomposition
of Section~\ref{sec:shadow}. Separate the signs of $H$ on
the original rays. In each class the observed values are an
affine image of one coordinate on a finite part of a unit
section. Their scalar depths are bounded by
Proposition~\ref{prop:scalar}, uniformly over the choices,
since affine changes with nonzero slope can be absorbed into
the tests. The two-color bound of Lemma~\ref{lem:oneway}
bounds the depth of the entire witness. Dependent forms add
at most a singleton. Taking the supremum over the witnesses
proves the converse without needing compactness of the entire
lift of a bounded quotient set.

In two dimensions complete a fixed nonzero denominator $h$ to
a dual basis $h,L$. Every $\ell_v$ has the form
$\alpha_vL+\beta_vh$. Thus the whole witness is already a
scalar witness for $L/h$. The opposite inequality was proved
in Section~\ref{sec:miss}.
\end{proof}

\subsection{Strict separation and the earlier implications}
\begin{cor}[Strict separation]\label{cor:sep}
In every $D\ge3$ the family in Theorem~\ref{th:ex} satisfies
\begin{equation}
 \boxed{\fixed_\eta(\Om)<\infty,\qquad
        r_{X,\eta}(\Om)=\rk_\eta(\Om)=\infty}
\end{equation}
for every fixed $0<\eta<1/2$, with $X$ the first coordinate.
\end{cor}
\begin{proof}
The fixed bound follows from Theorem~\ref{th:shadow}. For the
other bound the errors in the prefix tests tend to zero as
the block length increases. Given $\eta$ and target depth $q$,
take $n\ge q$ with $1/(400n)<\eta$ and truncate the witness to
depth $q$. The same first coordinate works for all blocks.
\end{proof}

\begin{cor}\label{cor:forward}
Failure of the uniform complete-gap cover in the section tests
implies the existence of Kakeya-type sets. For $D\ge3$ the
implications among the amended conditions of
\citet[Theorem 1.3]{KP} are exactly
\begin{equation}
 (1)\ \Longrightarrow\ (2)\ \Longleftrightarrow\ (3),
 \qquad (2)\not\Rightarrow(1),\quad(3)\not\Rightarrow(1).
\end{equation}
In dimension two all three amended conditions are equivalent.
\end{cor}
\begin{proof}
Failure of the cover forces infinite fixed rank by
Theorem~\ref{th:shadow}, hence infinite adaptive rank by lifting.
Apply Theorem~\ref{th:char} and Corollary~\ref{cor:bad}.
If (3) holds, finite adaptive rank is impossible by
Theorem~\ref{th:analytic}. This gives the remaining direction
from (3) to (2). Corollary~\ref{cor:kp} supplies the failed
implications and equality of the two ranks settles the plane.
\end{proof}

\subsection{The quantifier distinguishing the two classifications}
For a direction set $S$ define $Q(L,H;S)$ to be its set of
defined quotient values. The result can be summarized by the
following three tests, all at a single tolerance.
\begin{enumerate}
\item For every $L,H$, there is a bound on
$r^{\mathrm{sc}}_\eta(Q(L,H;S))$, possibly depending on the forms.
\item There is a single bound on $r^{\mathrm{sc}}_\eta(Q(L,H;S))$ for every
$L,H$.
\item There is a single bound on $r_{h,\eta}(S)$ for every $h$.
\end{enumerate}
The second implies the first by specialization. The third
implies the second by lifting each witness, since all its
numerators belong to $\spn(L,H)$. Theorem~\ref{th:shadow}
identifies the second test with the repaired cover criterion.
Theorem~\ref{th:char} identifies the third with analytic
boundedness. In the construction of Section~\ref{sec:example}
the second test holds with parameters uniform even across
degenerating pairs. Thus moving the bound outside the quantifier
over planes does not close the gap. The distinction lies within
a witness, at the stage of choosing its individual numerators.

There is a useful asymmetry in the proof of this distinction.
For the upper bound, one assumes a depth bound simultaneously
for all denominators in order to choose several coordinate
forms. For the lower bound, once an obstructing finite tree
has been found, all the work takes place in its one chart.
For the explicit example that chart works at every depth.
The characterization itself requires only a possibly different
chart for each target depth.

\section{Consequences and further questions}\label{sec:applications}

\subsection{Stability under elementary operations}
For $U\subset S$ rank is monotone by restriction of witnesses.
For finitely many sets and independent invertible maps $T_j$,
the fixed-denominator inequality and invariance imply
\begin{equation}
 1+\rk_\eta\left(\bigcup_{j=1}^k T_j S_j\right)
 \le\sum_{j=1}^k(1+\rk_\eta(S_j)).
\end{equation}
Here and below one normalizes nonzero vectors when needed.
Indeed for the left side at fixed $h$ each contribution is
measured with denominator $h\circ T_j$ on the original set.
The maps may have unboundedly different singular values.
Theorem~\ref{th:analytic} therefore gives a uniform conclusion
even for cylinder operators, although a circular cylinder need
not remain circular under any of the $T_j$.

There is a related monotonicity for an arbitrary linear map
$P$ to another space, after discarding zero images. Choose
one preimage for each leaf of a tree in the image. Pulling
all forms back by $P$ preserves \eqref{eq:tree} on those
leaves. Thus $\rk_\eta(PS)\le\rk_\eta(S)$. By
Corollary~\ref{cor:sep} uniform boundedness of these ranks
over two-dimensional targets does not give the converse in
dimension three.

\subsection{Closure and perturbations}
\begin{prop}
For any $0<\eta<\eta'<1/2$,
\begin{equation}
 \rk_\eta(S)\le\rk_\eta(\overline S)\le\rk_{\eta'}(S).
\end{equation}
In particular boundedness of either maximal operator at one
$p>1$ is invariant under closure of the direction set.
\end{prop}
\begin{proof}
Given a finite witness on $\overline S$, the denominator stays
nonzero on a neighborhood of each leaf. The finitely many
quotients required at that leaf are continuous there. Choose
a smaller neighborhood where all errors increase by less than
$\eta'-\eta$, taking the neighborhoods disjoint also in the
space of axes. Select an element of $S$ in each one. This gives
the second inequality. The first follows by inclusion and the
assertion about bounds by the tolerance lemma.
\end{proof}

This argument uses a perturbation size depending on the witness.
For example, on the chart $(1,w)$ a displacement of size $\delta$
costs at most $\delta\max_v\|\xi_v\|$ in a finite collection of
tests. Thus the precise-tree estimate still applies if the
original errors are at most $1/(800n)$ and
$\delta(1+\max_v\|\xi_v\|)\le1/(800n)$. The rapid growth of the
coefficients in Section~\ref{sec:example} shows why a single
positive perturbation radius for all depths is not supplied by
the proof.

\subsection{Frames with arbitrary side lengths}
Let $\mathcal F$ consist of ordered bases of $\R^D$ and take averages
over all translates of parallelotopes with edge vectors $t_i v_i$
for $(v_i)\in\mathcal F$ and independent $t_i>0$. Let $S$ be the
union of the edge directions. The same boundedness criterion is
$\rk(S)<\infty$. To see sufficiency, recenter at the test point
and double each length, at cost $2^D$. The determinant cancels
from the normalized integral in edge coordinates. Iterating $D_S$
$D$ times gives the bound, independently of the condition numbers.
For necessity use the open input and output of
Section~\ref{sec:path}. After returning to the original coordinates, for a selected segment choose a frame
containing its axis. A centered interval about the output point
of twelve times the segment length contains that segment. By
compactness inside the open input, sufficiently short positive
lengths in the other directions keep the whole portion over the
segment inside the input. The average is at least $1/12$.
The measure ratios prove restricted weak failure. Independence
of the side lengths is essential for this argument.

\subsection{A finite certificate}
For $N$ distinct rational axes the depth is at most
$\lfloor\log_2 N\rfloor$. Given a target depth, enumerate injections
of the leaves into the axes and choices of signs of their rational
representatives $u_s$. Choose signs making $h(u_s)>0$ and scale
all forms together to obtain the linear feasibility test
\begin{equation}
 h(u_s)\ge1,\qquad
 (i-\eta)h(u_s)\le\ell_v(u_s)\le(i+\eta)h(u_s)
 \quad(s\text{ beginning with }vi).
\end{equation}
A feasible system has a rational solution by elimination over the
rationals. The criterion for infinite families is uniformity over
all such finite witnesses, with real coefficients for general
directions. The depth bounds in the proof are qualitative. In
particular the refinement to precision $1/(400n)$ can require
much greater initial depth than $n$. Determining the optimal
operator norm as a function of depth remains a separate question.

\subsection{Endpoint behavior}
The existence of a restricted weak estimate in
Theorem~\ref{th:char} includes $p=1$. The all-exponents strong
conclusion begins at $p>1$. Even one axis has no strong
$L^1$ estimate. In coordinates $(x,y)$ parallel and perpendicular
to that axis, take the indicator of $[-1,1]\times B(0,1)$.
On $x>2$, $|y|<1$ the average of radius $x+1$ is at least
$1/(x+1)$. Integration in $x$ diverges. For the cylinder
operator use the tube with axial interval $[-1,x+1]$ and
cross section $B(0,1)$, giving the same divergence up to constants.

A separate illustration of why one must specify the endpoint
question comes from the example of Section~\ref{sec:example}.
If an estimate at a fixed level $\alpha=1/14$ bounded the
measure of the halo of every indicator by a fixed multiple of
its measure, the logarithmic lower bound would fail. Thus no
estimate with such a finite constant at that level is possible
there, regardless of the behavior stipulated at other levels.
For finite rank the strong bounds immediately give a finite
constant at each positive level. Finding its best dependence
as the level tends to zero is a finer problem.

\subsection{Quantitative questions}
The estimates have different losses. For a general tree we
first pass from a fixed tolerance to a tolerance proportional
to $1/n$, at cost $B_n+\cdots+B_n^n$ in depth. For
Section~\ref{sec:example} this loss is absent. The resulting
volume lower bound is logarithmic in the refined depth.
On the upper side even the discrete recursion for $C_D$ can
grow rapidly with $R$. These estimates leave open the optimal
growth of the largest norm among sets of rank at most $R$.
Another question is whether one can obtain the same volume
gain from a shallower fixed-tolerance tree by changing the arc
tests, while keeping the extension factor absolute. The proof
of Section~\ref{sec:path} locates the loss at the need to
preserve a survival probability after shortening every arc.

\appendix

\section{Remarks on earlier characterizations}\label{sec:appendix}

Page references are to version 2 of \citet{KP}. We examine the
recursive gaps (Definitions 2.1--2.7, pp.~9, 13, 17), the comparison
of trees (Proposition 3.5 and (3.12), pp.~26--28), and the localization
induction (Theorem 2.8, pp.~19--21). We then give an independent
proof of the implication in Proposition 3.6. The counterexample
to the main equivalence appears in Section~\ref{sec:example}.

\subsection{A missing gap at the limit point}\label{app:gaps}
The discrepancy starts at p.~9, before any tree is introduced.
For clarity, write the conditions on the controlling sequence as
\begin{equation}
 |a_{j+1}-a_*|\le\lambda |a_j-a_*|,\qquad
 \inf A<u<\sup A\quad(u\in U).
\end{equation}
The recursive test is imposed on $U\cap[a,b)$ for $a,b\in A$
with $a<b$ and $(a,b)\cap A=\varnothing$.
The index order of the sequence occurs in the first test. The
order on the line occurs in the last test.

Take $a_1=-1$ and $a_j=2^{1-j}$ for $j\ge2$. Then $a_*=0$,
$\lambda=1/2$ and both extreme values are attained. The only pairs
admitted by the recursive test are
\begin{equation}
 (a,b)=(2^{-j-1},2^{-j}),\qquad j\ge1.
\end{equation}
Indeed every positive candidate for the successor of $-1$ is
preceded by half that value. Every $U\subset(-1,0)$ has empty
intersection with every tested half-open interval. Thus even the
whole negative interval passes the recursion at order one.

Given a bounded $U\subset[-K,K]$, apply the affine map
$x\mapsto (2K+2)x+K+1$ to the sequence. Its missed interval
contains $[-K,K]$. The constant $1/2$ has not changed.
The same construction can be made separately on each projected
relatively compact set. This is permitted since Definitions 2.5
and 2.7 make the three parameters uniform but allow the covering
sets to vary. Literally, one may take $(N,\lambda,R)=(1,1/2,1)$
for every direction set.

Consequently the premise of Theorem 1.2 is empty on that reading.
Adding the limit to the division points makes $(-1,0)$ a genuine
gap, with a lower-order condition. This repairs the particular
defect above. It leaves untouched the example of
Section~\ref{sec:example}, since every positive-order cover there
can be made using only monotone control sequences on one side
of the center. This distinction is essential to the conclusion
about Theorem 2.8.

\subsection{A four-point test of (3.12)}\label{app:four}
On p.~27 the proof of Proposition 3.5 assumes the bounded supremum
in (3.11). For a fixed section and fixed coordinate $j$ it chooses
one point over each value of the projection. Write $W_j$ for the
selected representatives. In our notation the claimed estimate is
\begin{equation}\label{eq:false}
 s(\pi_j W)\le s(W_j).
\end{equation}
The intended next step is monotonicity under inclusion followed
by the one-dimensional covering Lemma 3.7. Thus in this proof the
bound on the multidimensional tree has to be transferred to its
one-dimensional image before that lemma is available.

\par\smallskip\noindent\textit{Convention for the max--min.}

Use nested half-open $M$-adic cubes. The splitting number is the
largest depth of a complete binary branching pattern after
contracting single-child chains. For a finite point set stop once
each occupied cube has one point. A terminal cube has value zero.
A parent inherits the largest child value, adding one precisely
when at least two children attain that value. Indeed a subtree
using two different children can guarantee one plus the smaller
of their two depths, while a subtree following one child can keep
its depth. This is the max--min formulation of (3.6)--(3.7)
with all terminal paths counted, or equivalently with finite
patterns witnessed on continuing rays. In an infinite point tree
each prescribed finite pattern has finite witnesses by choosing
points in its terminal cubes. We use this convention as in the
comb example of \citet[Section 3.3.1]{KP}. Allowing artificial dead
ends while counting only infinite paths would give a different
quantity on that example.

Write $s(W)$ for this splitting number on a specified grid,
$s(\varnothing)=-1$. On a common grid,
\begin{equation}\label{eq:join}
 s(U\cup W)+1\le (s(U)+1)+(s(W)+1).
\end{equation}
The coloring proof of Lemma~\ref{lem:union} applies to a branching
pattern, since two patterns in distinct children can be joined
at the parent. Alternatively the recursion proves it by induction.

\par\smallskip\noindent\textit{The two trees.}
For $M=2$ take
\begin{equation}
 W=\{(0.1,0.1),(0.3,0.6),(0.6,0.1),(0.8,0.6)\}.
\end{equation}
These are section coordinates of $(1,u,v)$ on $X=1$. Projection
on the first coordinate is injective, so the representative set
$W_1$ of \citet[Eq.~(3.12)]{KP} must be $W$. The four points occupy
different first-generation squares and the projected points
occupy all four second-generation intervals. Hence
\begin{equation}
 s(W_1)=1,\qquad s(\pi_1 W)=2.
\end{equation}
On page 28 the two lifts of a projected split are asserted to
lie in different children of the same parent at that height.
The first two points already lie in different first-generation
squares, though their first coordinates share a first-generation
interval.

Figure~\ref{fig:projection} traces the four points through both
trees. In particular, the second split below the left projected
child has no common first-generation square above it.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\draw[ink!60] (0,0) rectangle (5,5);
\draw[ink!60] (2.5,0)--(2.5,5) (0,2.5)--(5,2.5);
\foreach \x/\y/\t in {.5/.5/a,1.5/3/b,3/.5/c,4/3/d}{
\draw[ink!50,densely dotted] (\x,\y)--(\x,-.7);
\fill[valid] (\x,\y) circle(2.5pt) node[above right] {$\t$};
\fill[fail] (\x,-.7) circle(2.5pt) node[below=2pt] {$\t$};}
\draw (0,-.7)--(5,-.7);
\foreach \x in {0,1.25,2.5,3.75,5} \draw (\x,-.82)--(\x,-.58);
\node[left] at (0,-.7) {$\pi_1$};
\node[above] at (2.5,5) {Section $W$};
\node[above] at (10,5) {Occupied cells};
\node[dotpt] (top) at (10,4.72) {};
\foreach \x/\t in {7.6/a,9.2/b,10.8/c,12.4/d}{
\draw[valid,thick] (top)--(\x,3.82) node[dotpt]{} node[below=3pt] {$\t$};}
\node[right] at (12.65,4.15) {$s=1$};
\node[text=fail] at (10,2.56) {$s(\pi_1 W)\nleq s(W_1)$};
\foreach \x/\l/\r in {8.4/a/b,11.6/c/d}{
\draw[thick] (10,1.8)--(\x,.65) node[dotpt,fill=ink]{};
\draw[fail,thick] (\x-.8,-.7) node[dotpt,fill=fail]{} node[below=3pt] {$\l$}
--(\x,.65)--(\x+.8,-.7) node[dotpt,fill=fail]{} node[below=3pt] {$\r$};}
\node[dotpt,fill=ink] at (10,1.8) {};
\node[right] at (12.65,.65) {$s=2$};
\end{tikzpicture}
\caption{Failure of \citet[Eq.~(3.12)]{KP}. The points are labelled
in increasing order of first coordinate. Projection groups $a,b$
and $c,d$ into pairs before separating each pair. In the square
all four points separate at once. Unary continuations are omitted.}
\label{fig:projection}
\end{figure}

Here is the full occupancy calculation, with half-open intervals
and the first digit indexing the half of the unit interval.
\[
\begin{array}{c|cc|c}
 (u,v)&\floor{2u}&\floor{2v}&\floor{4u}\\ \hline
 (0.1,0.1)&0&0&0\\
 (0.3,0.6)&0&1&1\\
 (0.6,0.1)&1&0&2\\
 (0.8,0.6)&1&1&3
\end{array}
\]
The last column forces a second split on each side. The middle
two columns leave each occupied square with just a single ray.
There is no boundary choice or tie in the selection of a representative.
Moreover, any section of four rays has at most four points. A tree
of splitting number $q$ requires at least $2^q$ points in distinct
terminal cubes. Thus (3.11) itself holds uniformly here, for all
sections and rotations.

The inference on p.~28 would require the unprojected digits
through height $h(v)$ to agree whenever the projected digits
through that height agree. Injectivity of a projection on the
terminal points only gives uniqueness after all digits are
specified. In particular the split below $[0,1/2)$ is lost when
the two lifted points are already in separate squares. The
inequality on individual rays used in passing to the max--min
can fail for the full projected tree itself.

\subsection{No bound in terms of the rank of one lifted tree}\label{app:comb}
For an unbounded discrepancy set $N=2^n$ and take
\begin{equation}
 W_n=\{((k-1+1/3)2^{-N-n},(4/3)2^{-k}):1\le k\le N\}.
\end{equation}
The first coordinates agree through $N$ digits. The second
coordinates peel off one point at a time, so $s(W_n)=1$.
The first coordinates then fill all $2^n$ descendants at depth
$n$ below their common interval. This excludes every bound
depending only on the original splitting number.

Indeed $(4/3)2^{-k}\in[2^{-k},2^{1-k})$. At height $k-1$
all as yet unseparated indices $j\ge k$ share the bottom
interval. At height $k$ just the point indexed by $k$ enters
the upper half. This verifies the rank-one recursion at every
occupied nonsingleton node. For the projection one has
\begin{equation}
 2^N u_k=(k-1+1/3)2^{-n},\qquad
 \floor{2^{N+n}u_k}=k-1.
\end{equation}
The full binary pattern after the first $N$ digits is therefore
exact. In particular no additive error, multiplicative factor,
or finite-valued function of $s(W_1)$ repairs \eqref{eq:false}.
This leaves a genuine additional question. Proposition 3.5
takes a supremum over \emph{all} sections and orthonormal frames.
One might choose a new section for each desired depth. The next
construction addresses that quantifier directly.

\subsection{A uniform counterexample to the amended Proposition 3.5}\label{app:all}

We give a different example for this intermediate assertion under
Definition~\ref{def:gaps}. Enumerate in increasing block order and
then increasing $j$ the numbers
\begin{equation}
 X_m=\{2^{-m}+j2^{-2m-1}:0\le j<2^m\},\quad m\ge1,
\end{equation}
as $x_k$. Set $t_k=2^{-100k^2}$ and use directions
$(1,t_k,t_kx_k)$. In the section $Y=1$ the last coordinates
contain every $X_m$. Their scalar depths are unbounded. Indeed
an arithmetic progression of length $L$ contains two end pieces
of length $\lfloor L/20\rfloor$ sent within $1/10$ of zero
and one by normalizing the endpoints, for $L\ge20$. Iterate
on the pieces. Proposition~\ref{prop:scalar} precludes uniform
complete-gap covers.

The entire section at $Y=1$ need not be bounded. For each $m$ we
take only the finitely many points of its $m$th block. The ambient
coordinates of such a point are $(t_k^{-1},1,x_k)$ and its last
coordinate is a unit coordinate in the section. Thus the failure
just proved occurs within the exact relative compactness requirement.

\par\smallskip\noindent\textit{Cancellation of a denominator.}
We claim that for $M=2$ the supremum in (3.9) is at most nine.
Take unit normal $\nu=(a,b,c)$, $B=(b^2+c^2)^{1/2}$, $u_k=b+cx_k$.
The section points are
\begin{equation}
 P_k=(1,t_k,t_kx_k)/(a+t_ku_k),\qquad a+t_ku_k>0.
\end{equation}
For $i<j$, $|x_i-x_j|\ge2^{-2i-3}$ by the within-block spacing
and the gap of at least $2^{-m-2}$ to later blocks when $i$ is
in block $m\le i$. If $B>0$ at most one $k$ has
$|u_k|<B2^{-4k-10}$. For $|c|<B/3$ use $|b|-|c|>B/2$.
Otherwise two exceptions would imply
\begin{equation}
 (B/3)2^{-2i-3}\le |c||x_i-x_j|
 \le |u_i|+|u_j|<2B2^{-4i-10},
\end{equation}
which is impossible. Remove this possible exception. For the
remaining indices $d_k=t_k|u_k|$ satisfies
\begin{equation}
 d_j/d_i\le\sqrt2\,2^{4i+10-100(j^2-i^2)}<2^{-100}\qquad(i<j).
\end{equation}
There is at most one transition index $|a|/2<d_k<2|a|$.

\par\smallskip\noindent\textit{Two centers in the same section.}
If $d_k\le |a|/2$, then $a\ne0$ and
\begin{equation}
 |P_k-(1/a,0,0)|=
 \frac{t_k\sqrt{u_k^2+a^2(1+x_k^2)}}{|a||a+t_ku_k|}.
\end{equation}
The square root lies between $2^{-4k-11}$ and $2$ by the preceding
lower bound and $a^2+B^2=1$. Thus the ratio of the later radius to
the earlier is at most $6\,2^{4i+11-100(j^2-i^2)}<1/100$.
If $d_k\ge2|a|$, then $2/(3d_k)\le |P_k|\le4/d_k$.
The ratio of the earlier radius to the later is below $1/100$,
and replacing $|P_k|$ by $|P_k-\nu|=\sqrt{|P_k|^2-1}$ only
decreases that ratio. If $B=0$ the section is empty or the first
calculation applies directly. We have two radially separated
families and at most two individual points.

For clarity, the first distance formula comes from subtracting
$1/a$ from the first coordinate and factoring $t_k/(a+t_ku_k)$
from all three components. In the second regime
$d_k/2\le|a+t_ku_k|\le3d_k/2$ and the original vector has norm
between one and two. The improvement on moving the center follows
from $(u^2-1)/(v^2-1)\le u^2/v^2$ for $1\le u<v$.
These estimates also cover $a=0$, when all retained points are
in the second regime.

\par\smallskip\noindent\textit{A grid estimate independent of its origin.}
For any such family centered at $z$ and any orthogonal dyadic
square grid, a square of side $l$ containing at least two points
has maximum radius at most $\sqrt2 l/(1-1/100)<2l$, working
first with finite subsets. Count the coordinates of $z$ still
in the two defining intervals of the square, calling the count
$j$. In an excluded coordinate the farther half has distances
at least $l/2$, so contains at most one point. In an included
coordinate only one half preserves inclusion. Hence at most one
child preserving $j$ can have positive splitting number. By the
recursion the splitting number is at most $j+1\le3$. By
\eqref{eq:join} the total is at most $3+3+0+0+3=9$.
This covers all translations, rotations and common dilations
of the grid. Thus the hypothesis of Proposition 3.5 with complete
gaps holds and its conclusion fails. This example already has
a complicated single projection, unlike Theorem~\ref{th:ex}.

To spell out the last induction, if the proposed bound $j+1$
failed at a first parent, two children would both have to attain
$j+1$. A child with fewer included coordinates has bound at most
$j$, and a child with the same count but using a farther half
has at most one point. The only remaining choices are the nearer
halves in every excluded coordinate and the unique retaining
halves in every included coordinate. These specify just one child.
The half-open convention ensures uniqueness even on a boundary.
The finite-witness property then gives the bound for infinite sets.

The upper bound is independent of the chosen normal and of the
subset tested in the section. In particular the supremum in
(3.9) is finite for base two, whereas Proposition 3.5 asserts
infinitude for each base. The allowed coordinate changes there
are orthonormal in the section. Anisotropic compression of one
coordinate would change the family of grids being tested.

\subsection{The localization hypothesis in Theorem 2.8}\label{app:loc}

After reduction to a small cap in the positive orthant the
proof introduces a least order $N_{kj}$ for each ratio
$\omega_k/\omega_j$ on a piece of the direction set. Its proposed
induction parameter (2.16) is
\begin{equation}
 N_0(\Om)=N(\Om)+\sum_{(k,j)\in\Sigma^*}N_{kj}(\Om).
\end{equation}
There are two demands on a slice used in this argument. The
projection onto the chosen ratio should lose an order, and the
norm of the parent should be bounded by the supremum of the
norms of the slices. Each demand uses specific hypotheses on the
same thresholds.

On pages 20--21 of \citet{KP} the induction following (2.16) uses
special sequences for coordinate ratios. The sequence
$\theta_i=1+2^{-i}$ satisfies their distance decay about one,
but $\theta_{i+1}/\theta_i\to1$. The hypothesis immediately
before \citet[Theorem A]{PR} requires positive thresholds with
$\theta_{i+1}\le\lambda\theta_i$ for a fixed $\lambda<1$.
On a cap separated from every coordinate plane all positive
ratios lie in a compact subinterval of $(0,\infty)$. Only finitely
many zero-centered geometric slices meet that interval.
Subtracting separate limits changes the coordinate forms and
does not establish a decrease of the old sum of orders.

There is also an endpoint mismatch. The half-open intervals in
Definition 2.2 have the left endpoint included, whereas the
induction uses the right endpoint. With sequence $1,1/2,1/4,\ldots$
the set $\{3/8,1/2\}$ has at most one point per original gap but
two in $(1/4,1/2]$. Separating endpoints would address this local
issue. The example in Section~\ref{sec:example} rules out the
asserted general bound even with consistent endpoints.

More explicitly, if the positive ratios lie in $[b,B]$ with
$b>0$, the number of thresholds in this interval is at most
$1+\floor{\log(B/b)/\log(1/\lambda)}$. One further interval
can cross the lower endpoint. Thus cutting at genuine geometric
scales does not by itself resolve infinitely many small gaps
near an interior limit. Conversely, subtracting a limit $\alpha$
would use the pair
\begin{equation}
 e_k-\alpha e_j,\quad e_j,\qquad
 \langle e_k-\alpha e_j,e_j\rangle=-\alpha .
\end{equation}
A single nonorthogonal pair can be handled by conjugation for
line averages. The new pair changes the other ratios involving
that coordinate. The estimate in Section~\ref{sec:upper} requires
all pairs of one basis, and the rank argument in
Section~\ref{sec:odd} supplies them simultaneously.

Figure~\ref{fig:gaps} compares the two roles of a limit point.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[paper]
\node[anchor=west] at (0,3.2) {(a) Consecutive elements of the division set};
\draw[->] (0,2.3)--(13.7,2.3);
\draw[fail,very thick,dashed] (.5,2.3)--(8.5,2.3) node[midway,above] {untested gap};
\fill (.5,2.3) circle(2pt) node[below] {$-1$};
\foreach \x in {4,2,1,.5,.25,.125}
\fill[valid] ({8.5+\x},2.3) circle(1.6pt);
\draw[fill=white,fail] (8.5,2.3) circle(2pt) node[below=2pt] {$0$};
\node[below] at (12.5,2.3) {$1/2$};
\node[anchor=west] at (0,1) {(b) Thresholds accumulating inside a dyadic interval};
\draw[->] (0,0)--(13.7,0);
\foreach \x/\t in {.5/0,3.5/{1/2},6.5/1,12.5/2}
\draw (\x,-.12)--(\x,.12) node[below=7pt] {$\t$};
\foreach \x in {3,1.5,.75,.375,.1875,.09375}
\fill[fail] ({6.5+\x},0) circle(1.8pt);
\node[above] at (9.5,.13) {$\theta_i=1+2^{-i}$};
\end{tikzpicture}
\caption{In (a), adjoining zero creates the missing gap.
In (b), the thresholds already have a limit, but their ratios
approach one. A geometric sequence about zero has only finitely
many terms in $[1,2]$.}
\label{fig:gaps}
\end{figure}

\subsection{The valid comparison and Proposition 3.6}\label{sec:comparison}
For a product grid in $m$ dimensions the reverse comparison
\begin{equation}\label{eq:product}
 s(W)\le\sum_{j=1}^m s(\pi_j W)
\end{equation}
holds for nonempty $W$. To verify it on a finite pattern, attach
to each occupied cube the sum of the splitting numbers of the
projections of the points in that cube, using the induced grids.
This sum never increases down a branch. For two different children
some coordinate intervals differ. At least one of the two children
has a strict decrease in that coordinate, since otherwise the
parent projection could join two full-depth patterns. Induction
on the witnessed binary depth proves \eqref{eq:product}.

For completeness, uniform annular order on the line bounds the
splitting number on every $M$-adic grid for fixed $M$. Induct on
the order, using \eqref{eq:join} for unions and the cardinality
bound at order zero. For a part centered at $a$, every interval
of points with distances in $[r,(M+1)r]$ has splitting number at
most a uniform $B$, by the induction hypothesis on boundedly many
annuli. In a grid interval of length $l$ excluding $a$, every
child except the nearest has distances between $d+l/M$ and
$d+l$, where $d$ is the distance of $a$ to the parent. Thus all
but the nearest have rank at most $B$. Recursion on finite
truncations gives at most $B+1$ on intervals excluding $a$,
and at most $B+2$ on intervals containing $a$, since only one
child can contain it. Boundary coincidences obey the same bounds.

Now finite adaptive rank bounds the annular orders of all
section coordinates by Proposition~\ref{prop:scalar}. The preceding
paragraph and \eqref{eq:product} bound the entire supremum in
\citet[Eq.~(3.9)]{KP}. Consequently (3.9) implies infinite adaptive rank
and hence Kakeya-type sets. This independently proves the conclusion
of \citet[Proposition 3.6]{KP} under the splitting convention above.

\par\bigskip\noindent\begin{minipage}{\linewidth}\subsection{Locations and logical consequences}\label{app:map}
\begin{center}
\small\singlespacing
\begin{tabular}{@{}p{.35\linewidth}p{.32\linewidth}p{.26\linewidth}@{}}
\toprule
Location in \citet{KP} & Status & Analysis here\\
\midrule
Definition 1.1, pp.~3--4 & Indicator test valid & Cor.~\ref{cor:bad}\\
Theorem 1.2, p.~6 & Valid with complete gaps & Cor.~\ref{cor:forward}\\
Theorem 1.3, p.~6 & False for $D\ge3$ & Cor.~\ref{cor:kp}\\
Defs.~2.1--2.7, pp.~9--17 & Missing gap repaired & Sec.~\ref{app:gaps}\\
Theorem 2.8, pp.~19--21 & False for $D\ge3$ & Sec.~\ref{app:loc}, Cor.~\ref{cor:kp}\\
Proposition 3.5, p.~26 & False after repair & Sec.~\ref{app:all}\\
Proposition 3.6, p.~26 & Independent proof & Sec.~\ref{sec:comparison}\\
Eq.~(3.12), pp.~27--28 & False for four points & Secs.~\ref{app:four}--\ref{app:comb}\\
\bottomrule
\end{tabular}

\end{center}\end{minipage}\par

The failure of the estimate on p.~28 breaks the proposed proof
of Proposition 3.5. The example in Section~\ref{app:all} disproves
its repaired conclusion. Neither argument yields a set with
simple shadows and bad maximal estimates. For that purpose the
separate construction in Section~\ref{sec:example} is needed.
Conversely, the failure of Theorem 2.8 does not invalidate the
implication from a large cube tree to a configuration of tubes.
We prove that implication independently in
Section~\ref{sec:comparison}. No step in that proof invokes the
random construction of Sections 7--11 of \citet{KP}.

\section{Geometric lifting and auxiliary lemmas}\label{sec:lift}
\subsection{A finite planar input}
In the main proof a chart is chosen on the directions in the
original space. There is another transfer available when a
particular planar image already has a good configuration.
We give it here to distinguish two different claims. Projecting
a point tree can increase its splitting number. Lifting a family
of actual parallel segments can nevertheless preserve a useful
volume ratio. The latter assertion needs information about the
segments, including their directions and positions.

Let $L:\R^D\to\R^2$ have rank two. Let $B_j$ be compact
nondegenerate line segments in the plane and $v_j\ne0$ transverse
to $B_j$, for $1\le j\le N$. Define
\begin{equation}
 K=\bigcup_j(B_j+[0,1]v_j),\qquad
 E=\bigcup_j(B_j+[1/2,1]v_j).
\end{equation}
Suppose for each $j$ there is $u_j$ parallel to an axis in
$\Om$ with $Lu_j=v_j$. The scalar multiple specifying $u_j$
may depend on $j$ and have either sign.

\begin{prop}\label{prop:lift}
For $0<\gamma<1$ and $\delta>0$ there is a finite family of
circular tubes in the allowed directions of lengths at least
one and radii at most $\delta$ with
\begin{equation}
 \frac{|\bigcup 4P|}{|\bigcup P|}
 \ge(1-\gamma)\frac{|K|}{|E|}.
\end{equation}
\end{prop}
\begin{proof}
Choose a right inverse for $L$ and an isomorphism from
$\R^{D-2}$ to $\ker L$. Their sum is an isomorphism
$J:\R^2\times\R^{D-2}\to\R^D$ with $LJ(x,z)=x$.
Write $u_j=J(v_j,w_j)$ and set $C=\max_j\|w_j\|_\infty$.
Use $Q_R=[-R,R]^{D-2}$ with $R>C$. For $p\in B_j$ and
$z\in Q_R$ form all the segments
\begin{equation}
 t\longmapsto J(p+t v_j,z+t w_j),\qquad 0\le t\le1 .
\end{equation}
Write $G_R$ for their full union and $H_R$ for their union
over $1/2\le t\le1$. They are compact, since each is a
finite union of continuous images of compact parameter sets.

For $x\in K$ choose any representation $x=p+tv_j$. For
$\zeta\in Q_{R-C}$ the point $z=\zeta-tw_j$ lies in $Q_R$.
This proves the first inclusion below. The second follows
directly from the bound on the displacement.
\begin{equation}
 J(K\times Q_{R-C})\subset G_R,\qquad
 H_R\subset J(E\times Q_{R+C}).
\end{equation}
By change of variables the determinant cancels, giving
\begin{equation}\label{eq:lift}
 \frac{|G_R|}{|H_R|}\ge
 \left(\frac{R-C}{R+C}\right)^{D-2}\frac{|K|}{|E|}.
\end{equation}
For $D=2$ the kernel factor has volume one and this argument
requires no large box. Otherwise first choose $R$ making the
factor at least $1-\gamma/2$.

Dilate the whole configuration by a common factor
$b\ge\max_j 2/|u_j|$, so every last half has length at least one.
A circular tube about any such last half of radius $\rho$ lies
in the closed $\rho$-neighborhood of $bH_R$. These neighborhoods
decrease to the compact set $bH_R$ and are bounded for $\rho\le1$.
Choose $0<\rho\le\min(1,\delta)$ so their volume is at most
$(1+\gamma/2)|bH_R|$. The extended interval of that last half
under factor four about its midpoint is $[-1/4,7/4]$ in the
original parameter. Every point of the full segment lies strictly
inside the corresponding extended cylinder. The interiors cover
$bG_R$. Select a finite subcover by compactness. For the
unextended tubes the same neighborhood bound still holds, and
the extended union covers $bG_R$. Now \eqref{eq:lift} and
$(1-\gamma/2)/(1+\gamma/2)\ge1-\gamma$ conclude the proof.
\end{proof}

\subsection{What can be transferred}
For orthonormal $e,\nu$ use
$L(u)=(\nu\cdot u,e\cdot u)$. If the slope
$\sigma_j=e\cdot\omega_j/(\nu\cdot\omega_j)$ actually occurs,
then a planar displacement $v_j=l_j(1,\sigma_j)$ is realized by
$u_j=l_j\omega_j/(\nu\cdot\omega_j)$. The size of its component
in the kernel may be large. The order of choices in the proof
allows the compensating box to depend on this size. For each
stage one may choose a different projection and a different
box, since the extension factor remains four. Letting the
radius cap tend to zero proves \eqref{eq:kak} whenever the
planar ratios tend to infinity.

For comparison the planar construction in
\citet[Section 2, equations (2.17)--(2.18)]{Sol} has area
bounds of the form
\begin{equation}
 |K|\ge\frac{\log(1+n)}{2n},\qquad
 |E|\le\frac{27\log 2}{n}.
\end{equation}
If given a configuration with the hypotheses above and these
bounds, taking $\gamma=1/2$ gives a ratio at least
$\log(1+n)/(108\log2)$. The hypothesis about actual displacements
is essential to this substitution. A marked dyadic slope in a
planar construction need not be a projected direction of the
given set. The next observation quantifies the approximation
that is sufficient when a fixed finite family is available.

\subsection{Replacing finitely many approximate slopes}
\begin{lem}
For fixed $B_j,v_j$ as above the two areas in the proposition
depend continuously on the list of vectors at $(v_1,\ldots,v_N)$.
In particular, if each $v_j$ is in the closure of the nonzero
projected displacements, the conclusion holds with any prescribed
$0<\gamma<1$.
\end{lem}
\begin{proof}
Parametrize each $B_j$ by $p_j+s b_j$, $0\le s\le1$.
The matrix with columns $b_j,v_j$ is invertible. For sufficiently
small perturbations of $v_j$ the inverse matrix exists and
converges to the original inverse. For a point outside the
boundary of the original parallelogram, membership is consequently
eventually constant, by testing its two parameters against the
endpoint inequalities. This argument also works with parameter
interval $[1/2,1]$. A finite union of boundaries has measure
zero, and all the perturbed sets lie in a fixed bounded ball.
Dominated convergence gives convergence of both areas.
Since $|E|>0$, first choose realized displacements preserving
the ratio up to a factor $1-\gamma/2$ and then use
Proposition~\ref{prop:lift} with loss $\gamma/2$.
\end{proof}

The required accuracy can depend on the number and widths of
the strips. Thus an error estimate in slope alone, with a new
family of thinner strips at each stage, does not give a uniform
volume comparison. Section~\ref{sec:path} instead imposes its
errors on the actual leaf velocities and takes the tube radii
only after the open segment relation is known.

\subsection{A direct choice of phases for the example}
Theorem~\ref{th:ex} used the precise-tree case of
Theorem~\ref{th:real}. We give a second way to perform its
nonresonance step, which shows explicitly how the affine
corrections in that example enter the same line experiment.
It works without perturbing the normals of the slabs.

Fix one block in \eqref{eq:leaf}. For every prefix $v$ of
length $k-1$ choose $1<\beta_v<11/10$ so that the collection
of numbers $\beta_v/\delta_k$ is linearly independent over
$\mathbb Q$. This is possible by enumerating the vertices
and excluding at each stage the countable rational span of the
numbers already chosen, after multiplication by the current
$\delta_k$. Define
\begin{equation}
 \phi_v(X,Y,Z)=\frac{\beta_v}{\delta_k}
                (Z-C_vX-D_vY)\pmod1 .
\end{equation}
A nontrivial integer combination of transverse frequencies
has nonzero last component by construction. On a descendant
with next digit $\iota$ the speed differs from $\iota\beta_v$ by
at most
\begin{equation}
 \beta_v(\rho_k t_s+3\delta_{k+1}/\delta_k)
 \le \frac{11}{4000n}<\epsilon,
\end{equation}
using a zero final tail. Replace the arc test at $v$ by
$U_v-\iota\beta_v x\in I_\iota^e$. The two child subtrees may now
have unequal probabilities, which is why the parent formula
was written using $A$ and $B$ separately. On $J_E$ the
relative translation is in $(1/4,33/80)$, hence the overlap
of the full arcs is at least $1/4$ and at most $1/2$. On
$J_F$ the shortened overlap is bounded by $(11/10)x<2x$.
The two comparison recursions hold with exactly the constants
already used. During motion the corrected phase is now
$\phi_v-\iota\beta_v x$, and its change is again smaller than
$\epsilon$ throughout the segment.

Thus in the explicit family one can retain the prefix normal
at every vertex and vary only its scalar multiplier. The
simultaneous independence comes entirely from the $Z$
coordinate. The $Y$ terms are needed for the upper estimate
on fixed shadows and remain present in the same tube construction.
This verifies the two features on exactly the same directions
without a perturbation of any leaf.

\begingroup
\singlespacing
\clearpage
\noindent\textbf{AI use and author responsibility.}
OpenAI Codex assisted with mathematical reasoning, proof development, drafting and revising the manuscript, preparing the figures, and checking references. The authors take full responsibility for the content of this paper.
\par
\endgroup
\begin{center}\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Author & ORCID & Email\\\midrule
Yibo Peng & \href{https://orcid.org/0009-0005-6237-0079}{0009-0005-6237-0079} & \href{mailto:202411200039@mail.bnu.edu.cn}{\nolinkurl{202411200039@mail.bnu.edu.cn}}\\
Haotian Tang & \href{https://orcid.org/0009-0005-6434-6734}{0009-0005-6434-6734} & \href{mailto:202411101065@mail.bnu.edu.cn}{\nolinkurl{202411101065@mail.bnu.edu.cn}}\\
Zhihao Zheng & \href{https://orcid.org/0009-0002-0864-5009}{0009-0002-0864-5009} & \href{mailto:guanerzhishuigao@gmail.com}{\nolinkurl{guanerzhishuigao@gmail.com}}\\
\bottomrule
\end{tabular}
\end{center}
\end{document}